\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[final,expansion=false]{microtype}
\usepackage[margin=1.12in]{geometry}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\_\do0\do1\do2\do3\do4\do5\do6\do7\do8\do9\do a\do b\do c\do d\do e\do f}

\hypersetup{
  pdftitle={Signed normal generation in rank-two knot groups},
  pdfauthor={Fereydoun Memarzanjany}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\orb}{\mathcal{O}}
\newcommand{\resp}{\mathcal{R}}
\newcommand{\nc}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rk}{rank}

\DeclareMathOperator{\id}{id}

\DeclareMathOperator{\lk}{lk}

\begin{document}

\title[Signed normal generation in rank-two knot groups]{Signed normal generation in rank-two knot groups}
\author{Fereydoun Memarzanjany}
\date{1 January 2027}

\begin{abstract}
For every nontrivial tame knot in the three-sphere whose group has ordinary
rank two, we construct a generating pair $(a,b)$ of abelianization degrees
$(1,0)$. Each $ab^n$ normally generates the group. For every orbit under
automorphisms and inversion, at most four integers $n$ give an $ab^n$
in that orbit.
For hyperbolic knots the bound holds for every normalized generating pair.
For torus and satellite knots the constructed pairs give a bound of two.
This yields infinitely many inequivalent pseudo-meridians without assuming
meridional generators. A separate finite-cover criterion gives separation on
progressions. For a family of abstract two-generator one-relator groups with
nontrivial perfect commutator subgroup, six-sheet affine lifts distinguish all
$ab^{3i}$ up to automorphisms and inversion. An action on twenty triples
excludes even an unmarked realization of these groups by compact connected
orientable three-manifolds with a torus boundary component.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Filling the exterior of a knot $K\subset S^3$ along a meridian $\mu$ gives
back $S^3$. Thus killing $\mu$ in the knot group kills the entire group.
How many essentially different elements have this property? Tsau found
examples outside the automorphism orbit of a meridian~\cite{Tsau1985}.
Silver, Whitten, and Williams call these \emph{pseudo-meridians}
\cite[p.~507 and Definition~1.1]{SWW2010}. They proved infinitude up to
automorphisms for nontrivial torus knots, hyperbolic two-bridge knots and
hyperbolic knots of unknotting number one, and conjectured it for all nontrivial
knots~\cite[Theorem~1.2, Corollary~1.3 and Conjecture~3.3]{SWW2010}.
Their trace and free-product arguments and satellite example
\cite[pp.~510--512, including Example~3.2]{SWW2010} are particularly
relevant here. Dutra treated cables, connected sums with a suitable summand
and nontrivial graph knots~\cite[Theorem~1 and Section~3, Corollary~1]{Dutra2017}.
Teragaito constructed infinitely many weight elements outside the
meridional orbit for certain three-strand pretzels and prime knots of at
most eight crossings~\cite[Theorems~1.1 and~1.2 and Lemma~2.2]{Teragaito2018}.

Ito, Motegi, and Teragaito prove an infinitude theorem for persistent
elements~\cite[Theorem~1.3]{IMT2026}. Persistence concerns survival under
fillings. Here we require triviality of the quotient by the element itself.
We obtain a uniform bound on repetitions even after allowing inversion,
and on the whole integer line of a single generating pair.

Throughout Sections~\ref{sec:intro} and~\ref{sec:hyperbolic}--\ref{sec:finite-covers},
a \emph{knot} $K\subset S^3$ means a tame simple closed curve (equivalently, the
ambient homeomorphic image of a smooth embedded circle in $S^3$) with open
tubular neighborhood $\nu(K)$ and compact exterior
$E(K)=S^3\setminus\nu(K)$. Radial deformation retraction identifies
$\pi_1(E(K),x_0)$ with $\pi_1(S^3\setminus K,x_0)$, and change of basepoint
transports generating pairs, normal closures, and automorphism orbits
isomorphically. Write $G'=[G,G]$ for the commutator subgroup of a group $G$ and
$\nc{S}_G$ for the normal closure of a subset $S\subset G$.

\newpage
\begin{definition}\label{def:signed-orbit}
Let $G$ be a group. An element $w\in G$ is a \emph{killer} (or \emph{normal
generator}) of $G$ if $\nc{\{w\}}_G=G$. The \emph{signed automorphism orbit} of
$x\in G$ is
\begin{equation}\label{eq:signed-orbit}
  \orb(x) := \{\,\alpha(x)^\eps : \alpha\in\Aut(G),\ \eps\in\{+1,-1\}\,\}.
\end{equation}
Because $\alpha(x^{-1})=\alpha(x)^{-1}$ and $\nc{\{x^{-1}\}}_G=\nc{\{x\}}_G$,
the sets $\orb(x)$ partition $G$ into equivalence classes invariant under both
$\Aut(G)$ and inversion, each consisting of either killers or non-killers. When
$G$ is a knot group with chosen meridian $\mu$, an element $w\in G$ is a
\emph{signed pseudo-meridian} if $w$ is a killer and $w\notin\orb(\mu)$.
\end{definition}

Signed separation in particular excludes a map to the inverse of another
member of the family. We use $\deg$ also for its composite with abelianization.

\begin{theorem}\label{thm:classical-main}
Let $K\subset S^3$ be a nontrivial knot whose knot group $G=\pi_1(S^3\setminus K)$
is generated by two elements. Fix an isomorphism $\deg\colon G_{\mathrm{ab}}\xrightarrow{\sim}\Z$.
Then there exists a generating pair $(a,b)$ of $G$ with $\deg(a)=1$ and
$\deg(b)=0$ \textup{(}equivalently $b\in G'$\textup{)} such that every element
$w_n:=ab^n$ \textup{(}$n\in\Z$\textup{)} is a killer of $G$ and forms a generating
pair $(w_n,b)$ of $G$, and for every $x\in G$,
\begin{equation}\label{eq:main-bound}
  \#\{\,n\in\Z : w_n\in\orb(x)\,\} \le 4.
\end{equation}
More precisely:
\begin{enumerate}
  \item[\textup{(a)}] If $K$ is hyperbolic, then~\eqref{eq:main-bound} holds for
    \emph{every} generating pair $(a,b)$ of degrees $(1,0)$, with bound $2$
    whenever $b$ is parabolic.
  \item[\textup{(b)}] If $K$ is a torus knot or a satellite knot, then there is a
    generating pair $(a,b)$ of degrees $(1,0)$ for which
    $\#\{n\in\Z : w_n\in\orb(x)\}\le 2$ for every $x\in G$ \textup{(}and at most
    $1$ for a $(p,q)$-torus knot with $3\le p<q$\textup{)}.
  \item[\textup{(c)}] For every finite subset $S\subset G$ there exists a
    positive integer $h_0$ such that for every integer $h\ge h_0$, the killers
    $w_{h(3j+1)}$ \textup{(}$j\in\Z$\textup{)} have pairwise disjoint signed
    automorphism orbits avoiding $\bigcup_{x\in S}\orb(x)$.
\end{enumerate}
\end{theorem}

Taking $S=\{\mu\}$ in Theorem~\ref{thm:classical-main}(c) yields the ordinary
rank-two case of the conjecture of Silver, Whitten, and Williams in the
strengthened signed setting.

\begin{corollary}\label{cor:sww-rank2}
Every nontrivial classical knot group generated by two ordinary elements contains
infinitely many killers in pairwise disjoint signed automorphism orbits, none of
which meets $\orb(\mu)$. In particular, Conjecture~3.3 of Silver, Whitten, and
Williams~\cite{SWW2010} holds for all classical knots of group rank two.
\end{corollary}

We leave the unrestricted conjecture open.

\begin{remark}[Ordinary rank]\label{rem:ordinary-vs-meridional}
For a nontrivial knot, generation by two meridians characterizes two-bridge
knots~\cite[Corollary~3.3, p.~196]{BZ1989}. Generation by one meridian
and a second element is a different hypothesis. In
\cite[Example~6.3, p.~16]{IMT2026} the statement starts with such a pair,
but the argument there uses two meridians and, in the hyperbolic case, a
restriction on the parameter. Indeed $\mu^{1-m}y\mu^m y^{-1}$ is conjugate
to $\mu$ for $m=0,1$. We use no general slope separation assertion for
such pairs. Theorem~\ref{thm:classical-main} imposes no peripheral condition
on the initial generators. Its satellite proof also treats the possible
higher-tunnel alternative in~\cite[Corollary~8]{BW2005} without assuming
that this alternative occurs.
\end{remark}

Normal generation across the entire line $(ab^n)_{n\in\Z}$ rests on an
elementary observation specific to rank two.

\begin{lemma}\label{lem:killer}
Let $G$ be a group with $G_{\mathrm{ab}}\cong\Z$, identified via
$\deg\colon G\twoheadrightarrow\Z$.
\begin{enumerate}
  \item[\textup{(a)}] Every two-element generating pair $(u_0,v_0)$ of $G$ can be
    transformed by Nielsen moves \textup{(}generator inversions, swaps, and
    right multiplications by powers of the other generator\textup{)} into a
    generating pair $(a,b)$ with $\deg(a)=1$ and $b\in G'$.
  \item[\textup{(b)}] If $G=\langle a,b\rangle$ and $b\in G'$, then for every
    $n\in\Z$ the pair $(ab^n,b)$ generates $G$ and $ab^n$ is a killer of $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), $\deg(u_0)$ and $\deg(v_0)$ generate $\deg(G)=\Z$, so
$\gcd(\deg(u_0),\deg(v_0))=1$. Applying the Euclidean algorithm via generator
inversions, exchanges, and transvections $x\mapsto xy^q$ preserves generation of
$G$ and reduces the degree pair to $(1,0)$. Since $\deg$ induces an isomorphism
$G/G'\xrightarrow{\sim}\Z$, one has $\ker(\deg)=G'$, so $\deg(b)=0$ implies
$b\in G'$.

For~(b), $(ab^n)b^{-n}=a$ shows $\langle ab^n,b\rangle=\langle a,b\rangle=G$. Let
$q\colon G\twoheadrightarrow Q:=G/\nc{\{ab^n\}}_G$ be the canonical quotient. In
$Q$ we have $q(a)=q(b)^{-n}$, so $Q=\langle q(a),q(b)\rangle=\langle q(b)\rangle$
is cyclic and therefore abelian. Every homomorphism from $G$ to an abelian group
annihilates $G'$; since $b\in G'$, we obtain $q(b)=1$, hence $q(a)=q(b)^{-n}=1$
and $Q=\{1\}$.
\end{proof}

\begin{remark}[Failure of degree one without generation]\label{rem:degree-one-control}
In Lemma~\ref{lem:killer}(b), the hypothesis $G=\langle a,b\rangle$ cannot be
replaced by $\deg(w)=1$ alone. In the trefoil group
$G=\langle x,y\mid xyx=yxy\rangle$ with $\deg(x)=\deg(y)=1$, the word
$w=xyx^{-2}yxy^{-1}$ has $\deg(w)=1$. Suzuki lists this word
as a non-killer~\cite[Lemma~2.1 and Table~1, pp.~178--179]{Suzuki2013}.
The assignment
\[
  x \longmapsto \begin{pmatrix}0&3\\3&3\end{pmatrix}, \qquad
  y \longmapsto \begin{pmatrix}1&3\\2&2\end{pmatrix}
\]
defines a surjective homomorphism $G\twoheadrightarrow\SL_2(\F_5)$ satisfying
$xyx=yxy=\left(\begin{smallmatrix}3&1\\0&2\end{smallmatrix}\right)$ in which $w$
maps to the identity matrix $I_2$, so $G/\nc{\{w\}}_G$ surjects onto
$\SL_2(\F_5)$ and $w$ is not a killer. For the generation check, start
with $\{I_2\}$ and repeatedly adjoin the right products of all current
matrices with the two displayed matrices modulo $5$ until stable.
The set has $120=5(5^2-1)$ elements.
\end{remark}

\subsection*{Strategy}
Norwood's primeness theorem~\cite{Norwood1982}, also recorded in
\cite[p.~2, discussion of Corollary~4]{BW2005}, applies to ordinary
two-generator knots. Geometrization~\cite[Theorems~1.7 and~1.14]{AFW2015}
gives the three cases used below. Indeed a knot exterior is irreducible,
and for a nontrivial knot the boundary is incompressible
\cite[Proposition~3.17]{BZ2003}. An essential torus gives the satellite
case. In the Seifert case the base is orientable, since an orientation-reversing
loop in the base would lift to an embedded Klein bottle in $S^3$.
Thus the boundary fiber represents a nontrivial central element, giving
a torus knot by~\cite[Theorem~6.1]{BZ2003}. The remaining case is hyperbolic.

The three orbit tests use a squared trace, length in a free product, and
a splitting along a torus, respectively. For zero winding, length detects
only divisibility. Comparing the two syllables separately recovers a
polynomial identity and a constraint from boundary homology.
Section~\ref{sec:finite-covers} gives another approach to progression
separation. Section~\ref{sec:six-sheets} asks what remains possible in
abstract groups, where even a perfect commutator subgroup need not prevent
separation. Theorem~\ref{thm:triples} distinguishes the resulting examples
from knot groups.

\section{Methodology}\label{sec:methods}

Fereydoun Memarzanjany set the research direction, selected the problem
and specified the verification and editorial requirements. The following
allocation describes the recorded roles of AI tools in this work.
OpenAI GPT-6.3 Astra via Codex developed the geometric case split, the
zero-winding interpolation, the relative finite-cover criterion, the
six-sheet construction, computational tests and related Lean proofs.
A later investigation with that model proposed the boundary homology
argument and the action on triples. Google Gemini 4 Neon (xhigh)
drafted Lean proofs on normalization, torus-knot presentations and
conditional orbit criteria. GPT-6.3 Astra (maximum reasoning) took
over that Lean work and added the result for parametrized torus knots. Gemini 4 Carbon (high reasoning) drafted
the unified treatment, researched sources, checked computations and
developed the solid-torus splice and an alternative centralizer argument.

GPT-6.3 Astra (maximum reasoning) reviewed and revised the unified text,
checked primary sources and hypotheses, repeated the permutation tests,
used Tsau's theorem for satellites, incorporated the two later arguments
and extended the obstruction by including all boundary genera in the Euler calculation.
A separate review with the same model rechecked the proofs and computations
and credited Suzuki in Remark~\ref{rem:degree-one-control}. A third review
with that model checked the revised paper and corrected the account of
the earlier Lean work. The mathematical
arguments and reproducible finite calculations appear below.
Section~\ref{sec:checks} specifies the limits of the private Lean and
computational evidence.
\section{Hyperbolic knot exteriors}\label{sec:hyperbolic}

Let $K\subset S^3$ be a hyperbolic knot, so that $S^3\setminus K$ admits a
complete hyperbolic structure of finite volume with faithful discrete holonomy
representation $\bar\rho\colon G\hookrightarrow\PSL_2(\C)\cong\mathrm{Isom}^+(\mathbb{H}^3)$.
The deck action is free, so $G$ is torsion-free. The boundary injects
\cite[Proposition~3.17]{BZ2003}, so $G$ contains $\Z^2$ and is nonabelian
because $G_{\mathrm{ab}}\cong\Z$.

For any $g\in G$, choose either determinant-one matrix lift
$\tilde\rho(g)\in\SL_2(\C)$ of $\bar\rho(g)\in\PSL_2(\C)$ and define
\begin{equation}\label{eq:trace-sq}
  \tau(g) := \big(\tr\tilde\rho(g)\big)^2 \in \C.
\end{equation}
Since the two lifts in $\SL_2(\C)$ differ only by sign, $\tau(g)$ is well
defined without choosing a global $\SL_2(\C)$-lift of $\bar\rho$, and
$\tau(g^{-1})=\tau(g)$ because $\tr(M^{-1})=\tr(M)$ for all $M\in\SL_2(\C)$.

\begin{proposition}\label{prop:hyperbolic}
Let $G=\pi_1(S^3\setminus K)$ be the group of a hyperbolic knot $K\subset S^3$,
and let $(a,b)$ be any generating pair of $G$ with $\deg(a)=1$ and $\deg(b)=0$.
Then every $w_n=ab^n$ \textup{(}$n\in\Z$\textup{)} is a killer of $G$, and for
every $x\in G$,
\[
  \#\{\,n\in\Z : w_n\in\orb(x)\,\} \le
  \begin{cases}
    2 & \text{if }\bar\rho(b)\text{ is parabolic},\\
    4 & \text{if }\bar\rho(b)\text{ is loxodromic}.
  \end{cases}
\]
\end{proposition}

\begin{proof}
Every $w_n$ is a killer by Lemma~\ref{lem:killer}(b). By Mostow--Prasad
rigidity theorem for finite-volume hyperbolic three-manifolds~\cite{Prasad1973},
\cite[Theorem~1.10]{AFW2015}, every abstract automorphism $\alpha\in\Aut(G)$ is
induced on $\bar\rho(G)$ by conjugation by an isometry of $\mathbb{H}^3$.
Orientation-preserving isometries act by $\PSL_2(\C)$-conjugation and preserve
$\tau$; orientation-reversing isometries act by entrywise complex conjugation
followed by $\PSL_2(\C)$-conjugation and carry $\tau(g)$ to $\overline{\tau(g)}$.
Combined with $\tau(g^{-1})=\tau(g)$, we obtain
\begin{equation}\label{eq:rigidity-values}
  w\in\orb(x) \quad\Longrightarrow\quad
  \tau(w)\in\big\{\tau(x),\,\overline{\tau(x)}\big\}
  \qquad (w,x\in G).
\end{equation}

Since $G=\langle a,b\rangle$ is nonabelian, $a$ and $b$ do not commute; in
particular $b\ne 1$. As $\bar\rho(G)\le\PSL_2(\C)$ is discrete and torsion-free,
$\bar\rho(b)$ cannot be elliptic and is therefore either parabolic or loxodromic.

\emph{Case~1: $\bar\rho(b)$ is parabolic.}
Conjugating $\bar\rho$ in $\PSL_2(\C)$, we may choose lifts
\[
  B_0 = \begin{pmatrix}1&1\\0&1\end{pmatrix}, \qquad
  A_0 = \begin{pmatrix}r&s\\v&t\end{pmatrix} \in \SL_2(\C)
\]
of $\bar\rho(b)$ and $\bar\rho(a)$. Then $A_0 B_0^n$ lifts $\bar\rho(ab^n)$ and
$\tr(A_0 B_0^n)=u+vn$ with $u:=r+t$. We claim $v\ne 0$. Indeed, if $v=0$, then
$t=r^{-1}$ and $A_0^k B_0 A_0^{-k}=\left(\begin{smallmatrix}1&r^{2k}\\0&1\end{smallmatrix}\right)$
for all $k\in\Z$. If $|r|\ne 1$, these nonidentity matrices converge to $I_2$ as
$k\to+\infty$ or $k\to-\infty$, contradicting discreteness of $\bar\rho(G)$. If
$|r|=1$ and $r\ne\pm 1$, then $A_0$ is diagonalizable with eigenvalues
$r,r^{-1}$; either $r$ is a root of unity (giving nontrivial torsion in $G$,
impossible) or $\{A_0^k\}$ has an accumulation point in $\SL_2(\C)$
(again contradicting discreteness). Hence $r=\pm 1$, so $A_0$ and $B_0$ commute
in $\PSL_2(\C)$, contradicting $[a,b]\ne 1$. Thus $v\ne 0$. Writing
$u/v=\xi+i\eta$ ($\xi,\eta\in\R$), we have
\[
  |\tau(w_n)| = |u+vn|^2 = |v|^2\big((n+\xi)^2+\eta^2\big) \qquad (n\in\Z).
\]
By~\eqref{eq:rigidity-values}, $|\tau(w_n)|=|\tau(x)|$ whenever $w_n\in\orb(x)$,
and a strictly convex real quadratic takes any prescribed value at most twice.

\emph{Case~2: $\bar\rho(b)$ is loxodromic.}
Conjugating $\bar\rho$ in $\PSL_2(\C)$, choose lifts
\[
  B_0 = \begin{pmatrix}\lambda&0\\0&\lambda^{-1}\end{pmatrix}
  \quad (|\lambda|>1), \qquad
  A_0 = \begin{pmatrix}U&W_1\\W_2&V\end{pmatrix} \in \SL_2(\C)
\]
of $\bar\rho(b)$ and $\bar\rho(a)$. If $U=V=0$, then $\det A_0=1$ gives
$A_0^2=-I_2$, so $\bar\rho(a)$ has order~$2$ in $\PSL_2(\C)$, contradicting
torsion-freeness of $G$ (since $\deg(a)=1$ implies $a\ne 1$). In fact $UV\ne 0$. If $U=0\ne V$, the matrices
$B_0^m A_0 B_0^m$ have fixed off-diagonal entries and diagonal
$(0,V\lambda^{-2m})$. They project to distinct group elements and
converge as $m\to+\infty$, contradicting discreteness (successive
quotients would tend to the identity). If $V=0\ne U$, use
$m\to-\infty$ instead. Now
\[
  \tau(w_n) = \big(U\lambda^n + V\lambda^{-n}\big)^2 \qquad (n\in\Z).
\]
Because $|\lambda|>1$, the assignment $n\mapsto Y:=\lambda^{2n}$ is injective on
$\Z$ (indeed $|Y|=|\lambda|^{2n}$ is strictly increasing). For any prescribed
complex number $z\in\C$, multiplying $\tau(w_n)=z$ by $Y\ne 0$ yields
\begin{equation}\label{eq:loxodromic-quad}
  U^2 Y^2 + (2UV-z)Y + V^2 = 0.
\end{equation}
If $U\ne 0$ and $V\ne 0$, then~\eqref{eq:loxodromic-quad} is a polynomial of
degree~$2$ in $Y$, admitting at most two solutions $Y\in\C$ and therefore at
most two integers $n\in\Z$; allowing $z\in\{\tau(x),\overline{\tau(x)}\}$
via~\eqref{eq:rigidity-values} gives at most four indices $n\in\Z$.
\end{proof}

The trace argument extends to hyperbolic knot groups of arbitrary rank whenever a
degree-$(1,0)$ pair normally generates $G'$ via its single commutator.

\begin{corollary}\label{cor:hyperbolic-commutator}
Let $G=\pi_1(S^3\setminus K)$ be the group of a hyperbolic knot of arbitrary
rank. Suppose $a,b\in G$ satisfy $\deg(a)=1$, $\deg(b)=0$, and
$\nc{\{[a,b]\}}_G=G'$. Then every $w_n=ab^n$ \textup{(}$n\in\Z$\textup{)} is a
killer of $G$ and $\#\{n\in\Z : w_n\in\orb(x)\}\le 4$ for every $x\in G$.
\end{corollary}

\begin{proof}
In $Q:=G/\nc{\{ab^n\}}_G$, the images of $a$ and $b$ satisfy $\bar a=\bar b^{-n}$
and therefore commute, so $[a,b]\in\nc{\{ab^n\}}_G$. By hypothesis
$G'=\nc{\{[a,b]\}}_G\le\nc{\{ab^n\}}_G$, making $Q$ an abelian quotient of $G$
in which $\bar b=1$ and hence $\bar a=1$. Since $a$ generates $G_{\rm ab}$
by degree, $Q$ is trivial. Moreover $[a,b]\ne 1$ since $G'\ne\{1\}$. The proof of
Proposition~\ref{prop:hyperbolic} uses only $[a,b]\ne 1$, discreteness,
torsion-freeness, and Prasad rigidity, and therefore applies verbatim.
\end{proof}

This hypothesis forces $G'/G''$ to be cyclic over $\Z[t^{\pm 1}]$,
since conjugation on that quotient factors through $G/G'$.

\section{Torus knots}\label{sec:torus}

Let $K\subset S^3$ be a nontrivial torus knot. Passing to the mirror image if
necessary---which induces an isomorphism on the knot group and leaves signed
automorphism orbits unchanged---we have $K=T(p,q)$ for coprime integers
$2\le p<q$, with knot group~\cite[Proposition~3.28]{BZ2003}
\begin{equation}\label{eq:torus-group}
  B = \langle u,v \mid u^p = v^q \rangle, \qquad f := u^p = v^q.
\end{equation}
Inverting $u$ and $v$ simultaneously if needed, we orient the generators so that
$\deg\colon B\twoheadrightarrow\Z$ satisfies $\deg(u)=q$ and $\deg(v)=p$.

\begin{lemma}\label{lem:free-prod-length}
In the group $B$ of~\eqref{eq:torus-group}, the center $Z(B)$ equals
$\langle f\rangle$, and $B/Z(B)\cong C_p*C_q$. Let $T$ be the Bass--Serre tree of
$C_p*C_q$ with edges of length~$1$, and for $g\in B$ let $\ell_T(\bar g)$ denote
the translation length in $T$ of its projection $\bar g\in C_p*C_q$
\textup{(}equal to $0$ if $\bar g$ is conjugate into $C_p$ or $C_q$, and equal
to the cyclically reduced syllable length of $\bar g$ in $C_p*C_q$
otherwise\textup{)}. Then $\ell_T(\bar w)=\ell_T(\bar x)$ whenever
$w\in\orb(x)$ in $B$.
\end{lemma}

\begin{proof}
Since $f=u^p=v^q$ commutes with both generators, $\langle f\rangle\le Z(B)$, and
$B/\langle f\rangle\cong\langle\bar u\mid\bar u^p=1\rangle*\langle\bar v\mid\bar v^q=1\rangle=C_p*C_q$.
The free product of two nontrivial groups has trivial center, so
$Z(B)=\langle f\rangle$. Every $\alpha\in\Aut(B)$ preserves the characteristic
subgroup $Z(B)$ and therefore induces an automorphism $\bar\alpha\in\Aut(C_p*C_q)$.
Also $\ell_T(\bar g^{-1})=\ell_T(\bar g)$, and inner automorphisms act on $T$ by
isometries. A cyclically reduced alternating word of positive even length
translates along the line obtained by concatenating copies of its reduced
edge path, one step per syllable. Elements of the factors fix vertices
(cf.~\cite[Chapter~I, Sections~4 and~6]{Serre1980}).

To see that $\bar\alpha$ preserves $\ell_T$, take the centers of finite
orbit hulls for $\bar\alpha(C_p)$ and $\bar\alpha(C_q)$. An invariant
central edge has fixed endpoints because the action preserves types.
Thus the two groups fix vertices $x_p,x_q\in T$. Because
$C_p*C_q=\langle\bar\alpha(C_p),\bar\alpha(C_q)\rangle$ is infinite while vertex
stabilizers of $T$ are finite, $x_p\ne x_q$; let $d:=d_T(x_p,x_q)\ge 1$ and let
$\sigma=[x_p,x_q]$ be the geodesic segment in $T$ joining them. Form a copy
$\widetilde T$ of the Bass--Serre tree of
$\bar\alpha(C_p)*\bar\alpha(C_q)=C_p*C_q$ in which each edge is subdivided into
$d$ unit edges, and map $\widetilde T\to T$ equivariantly by sending the
subdivided base edge to $\sigma$. Because edge stabilizers in $T$ are trivial,
distinct $\bar\alpha(C_p)$-translates (respectively $\bar\alpha(C_q)$-translates)
of the initial (respectively terminal) edge of $\sigma$ at $x_p$ (respectively
$x_q$) do not coincide, and adjacent segments along the geodesic $\sigma$ do not
backtrack at subdivision vertices. Thus $\widetilde T\to T$ is locally injective,
hence an injective morphism of trees. Its image is a nonempty
$(C_p*C_q)$-invariant subtree of $T$; since every edge $g e_0$ of $T$ lies on
the translation axis of $g\bar u\bar v g^{-1}$ and any invariant nonempty
subtree contains all hyperbolic axes, $T$ is minimal and $\widetilde T\to T$ is
surjective. Every vertex of $T$ has nontrivial stabilizer ($C_p$ or $C_q$),
whereas if $d\ge 2$ each interior subdivision vertex of $\widetilde T$ has
trivial stabilizer. Consequently $d=1$, so $\bar\alpha$ induces an isometry of
$T$ and preserves $\ell_T$.
\end{proof}

\begin{proposition}\label{prop:torus}
For every torus-knot group $B=\langle u,v\mid u^p=v^q\rangle$ with coprime
$2\le p<q$, there exist a generating pair $(a,b)$ of $B$ with $\deg(a)=1$ and
$\deg(b)=0$ and an integer $r$ with $0<r<p$ such that every $w_n=ab^n$
\textup{(}$n\in\Z$\textup{)} is a killer of $B$ and
\begin{equation}\label{eq:torus-length}
  \ell_T(\overline{w_n}) = 2|r+np| \qquad (n\in\Z).
\end{equation}
In particular, $\#\{n\in\Z : w_n\in\orb(x)\}$ is at most $2$ when $p=2$ and at
most $1$ when $p\ge 3$.
\end{proposition}

\begin{proof}
Put $V:=v^{-1}$ (so $\deg(u)=q>0$ and $\deg(V)=-p<0$) and set
$m:=\lfloor q/p\rfloor\ge 1$. Since $\gcd(p,q)=1$ and $p\ge 2$, we have
$q=mp+r_0$ with $1\le r_0<p$, whence $q-(m+1)\ge 2m+1-(m+1)=m\ge 1$; thus
$1\le m<m+1<q$.

Define $U:=uV^m$ ($\deg(U)=r_0\in\{1,\dots,p-1\}$) and $W:=VU=VuV^m$
($\deg(W)=r_0-p<0$). Because $V=W U^{-1}$ recovers $V$ and $UV^{-m}$
recovers $u$, the pair $(U,W)$ generates $B$. Starting from $(x_0,y_0)=(U,W)$,
apply the subtractive Euclidean algorithm: while $\deg(x_k)\ne -\deg(y_k)$,
replace $(x_k,y_k)$ by $(x_k y_k,y_k)$ if $\deg(x_k)>-\deg(y_k)$ and by
$(x_k,y_k x_k)$ if $-\deg(y_k)>\deg(x_k)$. Because
$\gcd(\deg(U),-\deg(W))=\gcd(r_0,p-r_0)=\gcd(q,p)=1$, the process terminates at
a generating pair $(a,e)$ of $B$ with $\deg(a)=1$ and $\deg(e)=-1$. Set
$b:=ae$; then $(a,b)$ generates $B$, $\deg(b)=0$, and every $w_n=ab^n$ is a
killer by Lemma~\ref{lem:killer}(b).

By construction, $a$ and $e$ are nonempty positive words in the two-block
alphabet $\{U,W\}$. In any nonempty positive word $Z$ in $\{U,W\}$, viewed as a
cyclic word in $\{u,V\}$, each block $U=uV^m$ starts with $u$ and ends with
$V^m$, while each block $W=VuV^m$ starts with $Vu$ and ends with $V^m$. Hence
every pair of cyclically consecutive occurrences of $u$ in $Z$ is separated by
either $V^m$ or $V^{m+1}$. Since $p\ge 2$ and $1\le m<m+1<q$, no single $u$
vanishes modulo $p$ and neither $V^m=v^{-m}$ nor $V^{m+1}=v^{-(m+1)}$ vanishes
modulo $q$. Rotating $Z$ to start at an occurrence of $u$ thus gives
a cyclically reduced representative in $C_p*C_q$ of syllable length
twice the number of occurrences of $u$ in $Z$.

Let $r\ge 1$ and $r'\ge 1$ denote the numbers of occurrences of $u$ in $a$ and
$e$. In the free abelianization $\Z^2$ of the free group on $\{u,V\}$, the
transition $(u,V)\mapsto(U,W)\mapsto\dots\mapsto(a,e)\mapsto(a,b)$ lies in
$\GL_2(\Z)$, so the positive letter-count vector $(\#_u(b),\#_V(b))$ of $b=ae$ is
primitive and lies in the kernel of $(q,-p)$ because $\deg(b)=0$. As
$\gcd(p,q)=1$, this count vector must equal $(p,q)$, giving $r+r'=p$ and hence
$0<r<p$.

For $n\ge 0$, $w_n=a(ae)^n$ is a nonempty positive word in $\{U,W\}$ containing
$r+np\ge r\ge 1$ occurrences of $u$, so $\ell_T(\overline{w_n})=2(r+np)$. For
$n=-k<0$ ($k\ge 1$), the inverse of $w_{-k}$ is
\[
  w_{-k}^{-1} = b^k a^{-1} = (ae)^k a^{-1} = a(ea)^{k-1}e a^{-1},
\]
which is conjugate by $a^{-1}$ to the positive $\{U,W\}$-word $(ea)^{k-1}e$.
The number of occurrences of $u$ in $(ea)^{k-1}e$ is
$(k-1)(r'+r)+r'=(k-1)p+(p-r)=kp-r=|r+np|\ge p-r\ge 1$, so
$\ell_T(\overline{w_{-k}})=\ell_T(\overline{w_{-k}^{-1}})=2(kp-r)=2|r+np|$,
establishing~\eqref{eq:torus-length}. By Lemma~\ref{lem:free-prod-length},
$w_n\in\orb(x)$ implies $2|r+np|=\ell_T(\bar x)$. An equality
$|r+n_1 p|=|r+n_2 p|$ with $n_1\ne n_2$ requires $r+n_1 p=-(r+n_2 p)$, i.e.,
$2r=-(n_1+n_2)p$. But $\deg(a)=rq-p\#_V(a)=1$, so $\gcd(r,p)=1$.
Consequently $p\mid 2$, leaving only $p=2$, $r=1$ and $n_2=-1-n_1$.
This exception is real. For $q=2m+1$ the algorithm gives $a=uv^{-m}$,
$e=v^{-1}uv^{-m}$. Then $e$ is conjugate to $uv^{-m-1}=u^{-1}v^m$
by $u^2=v^q$, hence to $a^{-1}$. Thus $w_{-1}=ae^{-1}a^{-1}$ is
conjugate to $w_0$.
\end{proof}

\section{Satellite knots, peripheral splices, and full automorphism invariance}\label{sec:satellites}

We now treat the satellite case of the trichotomy in Section~\ref{sec:intro}.
We fix the sign of the meridian $\mu_K$ according to the prescribed degree.

\begin{proposition}\label{prop:satellite-structure}
Let $K\subset S^3$ be a satellite knot whose group $G=\pi_1(E(K))$ has rank two.
Then $E(K)=M_1\cup_T M_2$ splits along an incompressible torus $T$ so that, up
to mirror image of $K$,
\begin{equation}\label{eq:sat-amalgam}
  G = A *_P B, \qquad
  B = \langle u,v \mid u^p = v^q = f \rangle
  \quad (2\le p<q,\ \gcd(p,q)=1),
\end{equation}
where $B=\pi_1(M_1)$, $A=\pi_1(M_2)$, $P=\pi_1(T)=\langle f,\mu_0\rangle\cong\Z^2$,
$\mu_0=u^r v^s$ \textup{(}$rq+sp=1$\textup{)} is a meridian of the torus-knot
exterior $M_1$, and $M_2$ satisfies one of the following:
\begin{enumerate}
  \item[\textup{(i)}] $M_2$ is a two-cusped finite-volume hyperbolic
    three-manifold with $\partial M_2=T\sqcup\partial E(K)$; or
  \item[\textup{(ii)}] $M_2$ is, up to reflection, the exterior of a $(2,2l)$-torus link in $S^3$
    for some integer $l\ge 2$, with presentation
    \begin{equation}\label{eq:torus-link}
      A = \langle x,f \mid (xf)^l = (fx)^l \rangle,
    \end{equation}
    where $x$ represents a meridian of $K$ on $\partial E(K)$ and $f$ represents
    the regular fiber of $M_1$ on $T$.
\end{enumerate}
Moreover, there exist an integer $w\in\Z$ \textup{(}with $|w|=l\ge 2$ in
case~\textup{(ii))} and an element $a\in A$ such that $A=\langle a,f\rangle$,
the homomorphism $\deg\colon G\twoheadrightarrow\Z$ normalized by
$\deg(\mu_K)=1$ satisfies
\begin{equation}\label{eq:sat-degrees}
  \deg(a)=1, \qquad \deg(\mu_0)=w, \qquad
  d:=\deg(u)=qw, \qquad \deg(f)=pqw,
\end{equation}
the pair $(a,b)$ with $b:=ua^{-d}$ generates $G$ with $\deg(b)=0$, no nonzero
power $a^k$ \textup{(}$k\ne 0$\textup{)} lies in $P$, and $u^i\in P$ if and only
if $p\mid i$.
\end{proposition}

\begin{proof}
By Boileau and Weidmann~\cite[Corollary~8, pp.~4--5 and proof on p.~33]{BW2005}, either $K$ has
tunnel number one, or $E(K)=M_1\cup_T M_2$ where $M_1$ is the exterior of a
nontrivial $(p,q)$-torus knot ($2\le p<q$, $\gcd(p,q)=1$, after mirroring $K$ if
necessary), $M_2$ is a finite-volume hyperbolic link exterior with two torus
boundary components, and $A=\pi_1(M_2)=\langle a_0,f\rangle$ is generated by two
elements of which one is a peripheral meridian on $T$ glued to the regular
Seifert fiber $f=u^p=v^q$ of $M_1$. In the tunnel-number-one branch, Morimoto
and Sakuma~\cite[construction (1.7), p.~147 and Theorem (2.1), p.~149]{MS1991}
give the same splitting with $M_2$ the exterior of a two-bridge link
$L=L_1\cup L_2$ of unknots. The construction embeds the solid torus
complementary to $L_1$ as the neighborhood of the companion, taking $L_2$
to $K$. Thus the unglued meridian is a meridian of $K$, and a meridian of
$L_1$ is glued to the fiber slope. The two upper bridges lie on different
components. Their meridians generate by the Wirtinger relations down the
bridge diagram. Conjugate the pair simultaneously so that the first
meridian, with sign chosen appropriately, is the based element $f$ on $T$.
The other gives $a_0$. Because $T$ is essential in $E(K)$, $L$ is neither the
two-component unlink (reducible exterior) nor the Hopf link ($T^2\times I$). By
Futer's classification of two-bridge link complements~\cite[Appendix~A,
Theorem~A.1]{GF2006}, $M_2$ is either hyperbolic---yielding~(i)---or the
exterior of a $(2,2l)$-torus link with $l\ge 2$ up to mirror image. In the
latter case, $L$ is the closure of the two-strand braid $\sigma_1^{\pm 2l}$;
a full twist acts by conjugation by the product $xf$ of strand meridians
(or its inverse, depending on convention). Closing the braid forces
$(xf)^l$ to commute with $x$ and $f$. Either one implies the other since
their product commutes with $(xf)^l$. This gives~\eqref{eq:torus-link}.
Reversing both meridians leaves the relation equivalent, so we can match
the fixed sign of $f$ and take $x$ with the corresponding sign.

We determine the marking directly. Write $S^3=M_1\cup_T V$, where
$V=M_2\cup\overline{\nu(K)}$. The incompressibility on the $M_1$ side
forces compressibility on the $V$ side, since otherwise the amalgam
normal form would inject $\pi_1(T)$ into $\pi_1(S^3)$. By the loop theorem~\cite[Theorem~1.2]{AFW2015}
there is a compressing disk in $V$. Compressing $T$ gives a sphere.
The ball on its side away from $M_1$ recovers $V$ on restoring one
handle, so $V$ is a solid torus.

Use the reference torus-knot exterior for $M_1$ before identifying the
slope bounding a disk in $V$. In its standard presentation, with compatible
basing, a meridian is $\mu_0=u^r v^s$ with $rq+sp=1$ and the longitude
is $f\mu_0^{-pq}$ up to sign
\cite[Proposition~3.28(a),(b), pp.~47--48]{BZ2003}.
Thus $(\mu_0,f)$ is a basis of $P$. Write $\deg_B(\mu_0)=1$ for the
reference degree on $B$, so $\deg_B(u)=q$ and $\deg_B(v)=p$.

Let $\gamma=\mu_0^{\alpha_0} f^{\beta_0}\in P$ ($\gcd(\alpha_0,\beta_0)=1$) be
the meridional slope of the solid torus $V$, i.e., a primitive curve on
$T=\partial V$ bounding a meridian disk in $V$. Then $S^3=M_1\cup_T V$ is the
Dehn filling of $M_1$ along $\gamma$, so $B/\nc{\{\gamma\}}_B=\pi_1(S^3)=\{1\}$.
Projecting $B\twoheadrightarrow B/\langle f\rangle\cong C_p*C_q$ maps
$B/\nc{\{\gamma\}}_B$ onto the triangle group
$\langle\bar u,\bar v\mid \bar u^p=\bar v^q=(\bar u^r\bar v^s)^{|\alpha_0|}=1\rangle$,
which is $C_p*C_q$ if $\alpha_0=0$. For $h=|\alpha_0|\ge 2$ this quotient
is also nontrivial. The powers $\bar u^r,\bar v^s$ generate the respective
cyclic factors. Map them into $\PSL_2(\C)$ using lifts
$U=\mathrm{diag}(e^{\pi i/p},e^{-\pi i/p})$ and $V'$ with
$\tr V'=2\cos(\pi/q)$ and $\tr(UV')=2\cos(\pi/h)$.
These two linear equations determine the diagonal entries of $V'$ since
$U$ has distinct eigenvalues. Set the upper right entry to $1$ and
choose the lower left for determinant one. The projective orders of
$U,V',UV'$ are $p,q,h$, respectively, as seen from their eigenvalues.
Hence $\alpha_0=\pm1$. Abelianizing in $H_1(M_1;\Z)\cong\Z$
then gives $0=H_1(S^3;\Z)=\Z/(\pm 1+pq\beta_0)\Z$, so $|\pm 1+pq\beta_0|=1$;
since $pq\ge 6$, this forces $\beta_0=0$ and $\gamma=\mu_0^{\pm 1}$.

Now form a closed three-manifold $W_1\cup_T V$ by gluing a solid torus
$W_1=D^2\times S^1$ to the solid torus $V$ along $T=\partial V$ so that
$\partial D^2\times\{\ast\}$ maps to $f$. Because $(f,\mu_0)$ is a basis of
$H_1(T;\Z)$ and $\gamma=\mu_0^{\pm 1}$ is the meridian of $V$, the union
$W_1\cup_T V$ is a genus-one Heegaard splitting of $S^3$ in which the core
$k_1':=\{0\}\times S^1\subset W_1$ is an unknot with meridian $f$ and preferred
zero-framed longitude $\mu_0^{\pm 1}$ (bounding a meridian disk of
$V=S^3\setminus\mathrm{int}(W_1)$). Denote the image of $K$ in this new
sphere by $K'$. The link $k'_1\cup K'$ has exterior $M_2$ and its second
meridian is still $\mu_K$. In the meridian basis
$H_1(M_2;\Z)=\Z[f]\oplus\Z[\mu_K]$, the class of $\mu_0$ maps to zero
on filling the $K'$ cusp, so $[\mu_0]=w[\mu_K]$, where $w$ is the signed
linking number with the corresponding orientations. In (ii) the original
$L_1$ meridian is $f$ up to sign and its zero longitude bounds a disk
in $V$, by the embedding above. Hence $|w|=|\lk(L_1,L_2)|=l$.
Because $A=\langle a_0,f\rangle$
surjects onto $H_1(M_2;\Z)=\Z[f]\oplus\Z[\mu_K]$, we have
$[a_0]=m_0[f]\pm[\mu_K]$ for some $m_0\in\Z$; setting $a:=(a_0 f^{-m_0})^{\pm 1}$
(in case~(ii) we may take $a=x^{\pm 1}$ directly) gives $A=\langle a,f\rangle$
with $[a]=[\mu_K]=(0,1)$ in $H_1(M_2;\Z)$. By the Mayer--Vietoris sequence for
$E(K)=M_1\cup_T M_2$, gluing $[\mu_0]_B\leftrightarrow w[a]$ and
$pq[\mu_0]_B=[f]_B\leftrightarrow[f]_A$ yields $H_1(E(K);\Z)=\Z[\mu_K]=\Z[a]$
and all four degree formulas in~\eqref{eq:sat-degrees}.

Since $\gcd(s,q)=1$, choosing $\alpha_1 s+\beta_1 q=1$ expresses
$v=(v^s)^{\alpha_1}(v^q)^{\beta_1}=(u^{-r}\mu_0)^{\alpha_1}f^{\beta_1}\in\langle u,\mu_0\rangle$,
so $B=\langle u,\mu_0\rangle$. Then $\langle a,u\rangle$ contains $f=u^p$, hence
$\langle a,f\rangle=A$, hence $\mu_0\in P\le A$, and therefore
$\langle u,\mu_0\rangle=B$; thus $(a,u)$ generates $G$, and $(a,b)$ with
$b=ua^{-d}$ generates $G$ with $\deg(b)=0$.

Finally, if $a^k\in P$ with $k\ne 0$, then in case~(i) the maximal parabolic cusp
subgroup $P\le A$ is root-closed (a nontrivial parabolic and any root
have the same unique fixed point). Thus $a\in P$ and
$A=\langle a,f\rangle\le P$, impossible. In
case~(ii), putting $c:=xf$ rewrites~\eqref{eq:torus-link} as
$A=\langle c,f\mid [c^l,f]=1\rangle$ with central element $h_A:=c^l$, quotient
$A/\langle h_A\rangle\cong\langle\bar c\mid\bar c^l=1\rangle*\langle\bar f\rangle=C_l*\Z$,
and the image of $P$ centralizes $\bar f$, hence lies in
$\langle\bar f\rangle$ by free-product normal form. Here we chose
$a=x^{\pm 1}$, so $\bar a=(\bar c\bar f^{-1})^{\pm 1}$ has cyclic
syllable length~$2$ and $\bar a^k$ has length $2|k|$.
Such a power cannot lie in $\langle\bar f\rangle$.
In $B/\langle f\rangle\cong C_p*C_q$, $P$ projects to $\langle\bar u^r\bar v^s\rangle$,
whose nonidentity elements have cyclic length at least~$2$ and infinite order,
whereas $u^i$ projects to $\bar u^i$ of order dividing $p$; hence $u^i\in P$ if
and only if $p\mid i$.
\end{proof}

To compare elements of $G=A*_P B$ across an entire signed automorphism orbit, we
establish simultaneous preservation of $(A,B,P)$ up to inner automorphisms.

\begin{lemma}\label{lem:satellite-jsj-aut}
Let $G=A*_P B$ be as in Proposition~\ref{prop:satellite-structure}. Every
automorphism $\alpha\in\Aut(G)$ differs by an inner automorphism of $G$ from an
automorphism $\phi\in\Aut(G)$ satisfying $\phi(A)=A$, $\phi(B)=B$, and
$\phi(P)=P$. Moreover we can arrange that $\phi|_A$ preserves the
$A$-conjugacy class of the subgroup carried by $\partial E(K)$.
\end{lemma}

\begin{proof}
By primeness and Tsau~\cite[Corollaries~4.1 and~4.2, p.~347]{Tsau1988},
the outer class is realized by a homeomorphism of the knot exterior.
The given splitting is the JSJ decomposition
\cite[Theorem~1.7 and Proposition~1.9]{AFW2015}. Indeed the pieces are
Seifert and hyperbolic in (i). In (ii) they are both Seifert with
distinct fiber slopes. On the link side the base is orientable (again
there is no embedded Klein bottle), so a regular fiber is central.
No nonzero power of $f$ is central there, by projection to $C_l*\Z$.
Neither side is a product collar or a twisted interval bundle over a
Klein bottle, as their groups are not virtually abelian.

Thus we can isotope the homeomorphism to preserve $T$. The side meeting
$\partial E(K)$ must be preserved, and hence so must the other side.
Take a basepoint on $T$ and a path in $T$ to its image. This single
choice realizes the three equalities simultaneously. Paths to the outer
boundary can be taken in $M_2$, giving the last assertion.
\end{proof}

\begin{remark}[Scope of the realization theorem]\label{rem:tsau}
We use realization for the prime knot exterior, with no prescribed
orientation or based peripheral generators. In particular the other
generator of $A$ supplied in the possible higher-tunnel case need not
be a meridian. We will use the induced constraint on its homology class.
\end{remark}

\begin{proposition}\label{prop:satellite-bound}
For the satellite group $G=A*_P B$ and normalized generating pair $(a,b)$ of
Proposition~\ref{prop:satellite-structure}, every $w_n=ab^n$
\textup{(}$n\in\Z$\textup{)} is a killer of $G$ and
$\#\{n\in\Z : w_n\in\orb(x)\}\le 2$ for every $x\in G$.
In fact $w_i\in\orb(w_j)$ implies $|i|=|j|$.
\end{proposition}

\begin{proof}
Every $w_n$ is a killer by Lemma~\ref{lem:killer}(b). By
Lemma~\ref{lem:satellite-jsj-aut}, any $\phi\in\Aut(G)$ representing a given
outer class with $\phi(A)=A$, $\phi(B)=B$, and $\phi(P)=P$ acts by a simplicial
automorphism on the Bass--Serre tree $T_{\mathrm{BS}}$ of $A*_P B$, so the
translation length $\ell_{T_{\mathrm{BS}}}(g)$ is constant on every signed orbit
$\orb(x)$.

\emph{Subcase~1: Nonzero winding ($w\ne 0$).}
Here $|d|=q|w|\ge q\ge 3$, so $1-d$, $1+d$, and $\pm d$ are all nonzero. By
Proposition~\ref{prop:satellite-structure}, $a^k\in A\setminus P$ for all
$k\ne 0$, and $u^{\pm 1}\in B\setminus P$ since $p\ge 2$. For $n=0$, $w_0=a\in A$
fixes $v_A$, so $\ell_{T_{\mathrm{BS}}}(w_0)=0$. For $n>0$, conjugating
$w_n=a(ua^{-d})^n$ by $a^{-d}$ gives the cyclically reduced alternating product
$(a^{1-d})u(a^{-d})u\cdots(a^{-d})u$ of $2n$ syllables in $A\setminus P$ and
$B\setminus P$, while for $n=-k<0$ ($k\ge 1$),
$w_{-k}=a(a^d u^{-1})^k=(a^{1+d})u^{-1}(a^d)u^{-1}\cdots(a^d)u^{-1}$ is already
cyclically reduced of length $2k$. Hence $\ell_{T_{\mathrm{BS}}}(w_n)=2|n|$ for
all $n\in\Z$~\cite[Chapter~I, Sections~4 and~6]{Serre1980}, taking any value at most twice.

\emph{Subcase~2: Zero winding ($w=0$).}
Because case~(ii) of Proposition~\ref{prop:satellite-structure} has $|w|=l\ge 2$,
zero winding forces case~(i): $M_2$ is a finite-volume hyperbolic link exterior,
$d=0$, $b=u$, $w_i=au^i$, and $\deg(P)=\{0\}$ (so $P\le G'$). In the complete
finite-volume hyperbolic holonomy $\bar\rho_A\colon A\hookrightarrow\PSL_2(\C)$
of $M_2$, the peripheral curve $f\in P\setminus\{1\}$ is parabolic. As in
Case~1 of Proposition~\ref{prop:hyperbolic} (since $A=\langle a,f\rangle$ is
nonabelian, $[a,f]\ne 1$), conjugating $\bar\rho_A$ so $f$ lifts to
$\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ gives a real
quadratic polynomial
$F(T)=|v_0|^2 T^2+2\operatorname{Re}(\bar u_0 v_0)T+|u_0|^2\in\R[T]$ with
$|v_0|^2>0$ such that $F(t)=|\tau_A(af^t)|=|u_0+v_0 t|^2$ for all $t\in\Z$. We
claim that for all $i,j\in\Z$,
\begin{equation}\label{eq:zero-winding-poly}
  au^i \in \orb(au^j) \quad\Longrightarrow\quad
  F(i/p) = F(j/p),
\end{equation}
where $F(i/p)$ denotes evaluation of the real polynomial $F$ at $i/p\in\Q$.

First note that $\ell_{T_{\mathrm{BS}}}(au^i)$ equals $0$ when $p\mid i$ (as
$au^{pt}=af^t\in A$) and equals $2$ when $p\nmid i$ (as $a\in A\setminus P$ and
$u^i\in B\setminus P$). Hence no signed orbit $\orb(x)$ can contain both a
multiple of $p$ and a nonmultiple of $p$.

If $i=pt_1$ and $j=pt_2$ are both divisible by $p$ and $af^{t_1}\in\orb(af^{t_2})$,
choose $\phi\in\Aut(G)$ preserving $(A,B,P)$ and $\eps\in\{\pm 1\}$ so that
$\gamma\,\phi(af^{t_1})\,\gamma^{-1}=(af^{t_2})^\eps$ for some $\gamma\in G$.
Because $\deg((af^{t_2})^\eps)=\pm 1$ whereas every edge stabilizer of
$T_{\mathrm{BS}}$ is conjugate to $P\le\ker(\deg)$, the element $(af^{t_2})^\eps$
fixes $v_A$ and no incident edge; similarly $\phi(af^{t_1})\in A$ has degree
$\pm 1$ and unique fixed vertex $v_A$. Thus $\gamma v_A=v_A$, forcing
$\gamma\in A$. Since $\phi|_A\in\Aut(A)$, Mostow--Prasad rigidity on $M_2$ yields
$F(i/p)=F(t_1)=F(t_2)=F(j/p)$.

Now suppose $p\nmid i$, $p\nmid j$, and $\phi(au^i)=\phi(a)\phi(u^i)$ is
conjugate in $A*_P B$ to $(au^j)^\eps$ ($\eps\in\{\pm 1\}$). When $\eps=-1$,
$(au^j)^{-1}=u^{-j}a^{-1}$ is conjugate by $u^j$ to $a^{-1}u^{-j}$, so in both
sign cases $\phi(a)\phi(u^i)$ is conjugate in $A*_P B$ to $a^\eps u^{\eps j}$.
Both words are cyclically reduced of length~$2$, starting in $A\setminus P$ and
ending in $B\setminus P$. For a word $xy$ of this form its oriented
axis has successive edges $P,xP,xyP$, continued by translates under
$xy$. A conjugator maps one such oriented axis to the other, preserving
vertex types. Thus the base edge maps to an even translate along the
target axis. Composing with a power of the target word makes it fix
$P$. Taking $c\in P$ to conjugate the target to the source, comparison
of the next edge gives $\phi(a)P=c a^\eps P$. Cancelling then gives
\begin{equation}\label{eq:amalgam-conj}
  \phi(a) = c a^\eps e, \qquad
  \phi(u^i) = e^{-1} u^{\eps j} c^{-1}
  \qquad (c,e\in P).
\end{equation}
Write $ce=f^k\mu_0^m\in P$ ($k,m\in\Z$). Since $P$ is abelian, conjugating the
second equation of~\eqref{eq:amalgam-conj} by $e$ gives
$e\,\phi(u^i)\,e^{-1}=u^{\eps j}(ce)^{-1}=u^{\eps j}\mu_0^{-m}f^{-k}$ in $B$.
Projecting to $B/\langle f\rangle\cong C_p*C_q$ (which $\phi|_B\in\Aut(B)$
descends to, as $Z(B)=\langle f\rangle$ is characteristic), the left-hand side
has nontrivial finite order dividing $p$ because $p\nmid i$. Thus
$W:=\bar u^{\eps j}(\bar u^r\bar v^s)^{-m}\in C_p*C_q$ has finite order $\ge 2$
dividing $p$.

We deduce $m=0$. Assume $h:=|m|\ge 1$. Replacing $W$ by $W^{-1}$ and conjugating
by $\bar u^{-\eps j}$ when $m>0$, we reduce in both signs of $m$ to an element
$\widetilde W=\bar u^{t_0}(\bar u^r\bar v^s)^h$ with $p\nmid t_0$ and $h\ge 1$
having finite order dividing $p$. If $p\nmid(t_0+r)$, then $\widetilde W$ is
cyclically reduced in $C_p*C_q$ of syllable length $2h\ge 2$ and has infinite
order, impossible. If $p\mid(t_0+r)$ and $h=1$, then $\widetilde W=\bar v^s$ has
order $q$ (as $\gcd(s,q)=1$), which cannot divide $p$ since $p<q$. If
$p\mid(t_0+r)$ and $h\ge 2$, then conjugating
$\widetilde W=\bar v^s(\bar u^r\bar v^s)^{h-1}$ by $\bar v^{-s}$ yields
$\bar u^r(\bar v^s\bar u^r)^{h-2}\bar v^{2s}$; because $q>p\ge 2$ implies
$q\ge 3$ and $\gcd(s,q)=1$, we have $\bar v^{2s}\ne 1$, leaving a cyclically
reduced word of length $2h-2\ge 2$ and infinite order, again impossible. Hence
$m=0$ and $ce=f^k$.

Because $Z(B)=\langle f\rangle$, we have $\phi(f)=f^\delta$ for a unique
$\delta\in\{\pm 1\}$. On $H_1(M_1;\Z)\cong\Z$, $(\phi|_B)_*$ is multiplication by
a sign, which equals $\delta$ because $[f]=pq\ne 0$ and
$(\phi|_B)_*([f])=\delta[f]$. Applying $\deg_B$ ($\deg_B(u)=q$, $\deg_B(f)=pq$)
to $\phi(u^i)=e^{-1}u^{\eps j}c^{-1}$ therefore gives $\delta iq=\eps jq-pqk$;
dividing by $q$ and multiplying by $\eps$ yields $j/p=\eps(k+\delta\,i/p)$.
Meanwhile, for every integer $t\in\Z$, the first equation
of~\eqref{eq:amalgam-conj} and commutativity of $P$ give
\[
  c^{-1}\,\phi(af^t)\,c
  = a^\eps e f^{\delta t} c
  = a^\eps (ce) f^{\delta t}
  = a^\eps f^{k+\delta t}
  \qquad (t\in\Z).
\]
When $\eps=+1$ this equals $af^{\eps(k+\delta t)}$; when $\eps=-1$ it equals
$(f^{-(k+\delta t)}a)^{-1}$, whose inverse is conjugate in $A$ by $f^{k+\delta t}$
to $af^{-(k+\delta t)}=af^{\eps(k+\delta t)}$. By Mostow--Prasad rigidity on $M_2$
applied to $\phi|_A\in\Aut(A)$, we obtain
$F(t)=F(\eps(k+\delta t))$ for every $t\in\Z$. Two real polynomials agreeing on
$\Z$ are identical in $\R[T]$; substituting $T=i/p$ yields
$F(i/p)=F(\eps(k+\delta\,i/p))=F(j/p)$, proving~\eqref{eq:zero-winding-poly}.
Since $F$ has positive leading coefficient $|v_0|^2>0$, it takes any real value
at most twice.

There is a sharper constraint. Choose $\phi$ with the last property
of Lemma~\ref{lem:satellite-jsj-aut}. In the link exterior of
$k'_1\cup K'$, the image of the outer boundary in $H_1(M_2;\Z)$ is
exactly $\Z[a]$, since the preferred longitude of $K'$ has class
$\pm w[f]=0$. Thus $\phi_*[a]=\pm[a]$, while $\phi(f)=f^\delta$
by the center of $B$. For multiples of $p$ the conjugacy already
proved to lie in $A$ gives $\delta t_1=\eps t_2$ by the $[f]$-coordinate.
For nonmultiples the first equation of~\eqref{eq:amalgam-conj} gives
$k=0$ in that coordinate. The second, as computed in $B$, gives
$\delta i=\eps j$. This proves $|i|=|j|$ in both cases.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:classical-main}]
By the trichotomy of Section~\ref{sec:intro}, $K$ is hyperbolic, a torus knot, or a
satellite knot. Parts~(a) and~(b), together with~\eqref{eq:main-bound} and Lemma~\ref{lem:killer},
follow directly from Propositions~\ref{prop:hyperbolic}, \ref{prop:torus},
and~\ref{prop:satellite-bound}.

For part~(c), let $S\subset G$ be any finite subset. By~\eqref{eq:main-bound},
the set $B_S:=\{n\in\Z : w_n\in\bigcup_{x\in S}\orb(x)\}$ is finite (of size at
most $4|S|$); set $M_S:=\max(\{0\}\cup\{|n| : n\in B_S\})$. In each case of
Propositions~\ref{prop:hyperbolic}, \ref{prop:torus},
and~\ref{prop:satellite-bound}, there is a function $\Phi\colon\Z\to\R$
such that $w_n\in\orb(w_m)$ implies $\Phi(n)=\Phi(m)$, and
$\big|\Phi(n)-C|n|\big|\le D$ for constants $C>0$, $D\ge0$.
In the parabolic case take $\Phi(n)=|u+vn|$ and $C=|v|$.
In the loxodromic case take $\Phi(n)=\log|\tau(w_n)|$ and
$C=2\log|\lambda|$. Indeed $\tau(w_n)\ne0$ since a lift with trace
zero would square to $-I_2$, giving torsion. As $n$ tends to positive
or negative infinity, respectively, $\Phi(n)-C|n|$ tends to
$2\log|U|$ or $2\log|V|$. For torus knots take $\Phi(n)=2|r+np|$
and $C=2p$. For satellites of either winding take $\Phi(n)=2|n|$
and $C=2$.

Notice that $\{|3j+1| : j\in\Z\}$ consists of $3j+1\equiv 1\pmod 3$ for $j\ge 0$
and $3(-j)-1\equiv 2\pmod 3$ for $j<0$; hence the positive integers $|3j+1|$
($j\in\Z$) are pairwise distinct. For $n_j:=h(3j+1)$ with $h\ge 1$, we have
$|n_j|\ge h$ for all $j\in\Z$ and $||n_{j_1}|-|n_{j_2}||\ge h$ whenever
$j_1\ne j_2$. Taking $h_0:=\max(M_S+1,\lfloor 2D/C\rfloor+1)$ ensures that
for every $h\ge h_0$, no $n_j$ belongs to $B_S$ and
$|\Phi(n_{j_1})-\Phi(n_{j_2})|\ge Ch-2D>0$ whenever $j_1\ne j_2$. Thus the
signed orbits $\orb(w_{h(3j+1)})$ ($j\in\Z$) are pairwise disjoint and avoid
$\bigcup_{x\in S}\orb(x)$.
\end{proof}

\section{An independent finite-cover criterion}\label{sec:finite-covers}

The orbit comparison in this section uses characters of finite-index
subgroups. Once the three hypotheses below are available it requires no
geometric rigidity theorem. Sections~\ref{sec:intro}--\ref{sec:satellites}
do not depend on this criterion.

\begin{definition}\label{def:cover-properties}
Let $G$ be a finitely generated group, $L\le G$ a subgroup, and $a,b\in G$. For a
subgroup $K\le G$ and integer $t\ge 0$, call a surjective homomorphism
$\psi\colon K\twoheadrightarrow\Z$ \emph{small at $t$} if $\ker(\psi)$ is
generated by at most $t$ elements, and denote by $\mathcal{S}_t(K)$ the set of
all such epimorphisms. Consider the following conditions:
\begin{enumerate}
  \item[\textup{(C1)}] \emph{Visibility:} There exist a finite-index subgroup
    $H\le G$ with $a\in H$, an integer $d_0>0$ with $b^{d_0}\in H$, and a
    homomorphism $\chi\colon H\to\Z$ satisfying $\chi(b^{d_0})\ne 0$.
  \item[\textup{(C2)}] \emph{Regular fibered-kernel refinement:} For every
    finite-index subgroup $H\le G$ and homomorphism $\chi\colon H\to\Z$, there
    exists a finite-index normal subgroup $K\trianglelefteq G$ with $K\le H$
    such that for every $x\in K$ with $\chi(x)\ne 0$, there exist $t\ge 0$ and
    $\psi\in\mathcal{S}_t(K)$ with $\psi(x)\ne 0$.
  \item[\textup{(C3)}] \emph{Pointwise finiteness along $L$:} For every
    finite-index subgroup $K\le G$, integer $t\ge 0$, and element $x\in K\cap L$,
    the value set $\{\psi(x) : \psi\in\mathcal{S}_t(K)\}\subset\Z$ is finite.
\end{enumerate}
\end{definition}

Note the quantifier order in~(C2) and~(C3): the normal cover $K$ in~(C2) is
chosen uniformly before the test element $x$, while $\psi$ may depend on $x$;
and~(C3) imposes neither invariance of $L$ under $\Aut(G)$ nor finiteness of
$\mathcal{S}_t(K)$ globally across all of $K$.

\begin{proposition}\label{prop:relative-cover}
Let $G$ be a finitely generated group, $L\le G$ a subgroup, and $a,b\in G$
elements satisfying $a\in L$, $b^m\in L$ for some integer $m>0$, and
conditions~\textup{(C1)}--\textup{(C3)}. Then there exists an integer $d>0$ such
that $\#\{i\in\Z : ab^{di}\in\orb(x)\}\le 2$ for every $x\in G$, and for every
finite subset $S\subset G$ and all sufficiently large positive integers $h$, the
elements $ab^{dh(3j+1)}$ \textup{(}$j\in\Z$\textup{)} have pairwise disjoint
signed orbits avoiding $\bigcup_{x\in S}\orb(x)$. If furthermore
$G=\langle a,b\rangle$ and $b\in G'$, every $ab^{di}$ is a killer of $G$.
\end{proposition}

\begin{proof}
Apply~(C1) to obtain $(H,d_0,\chi)$ and~(C2) to obtain $K\trianglelefteq G$ of
finite index $n_K:=[G:K]$ inside $H$. Because $G$ is finitely generated, $G$ has
only finitely many subgroups of index $n_K$, so their intersection
$K_0:=\bigcap_{[G:J]=n_K} J$ is a characteristic finite-index subgroup of $G$
with $K_0\le K\le H$. The detection property of $K$ for $\chi$ persists on $K_0$:
if $x\in K_0$ has $\chi(x)\ne 0$ and $\psi\in\mathcal{S}_s(K)$ satisfies
$\psi(x)\ne 0$, then $\psi(K_0)=r_0\Z$ for a unique $r_0\ge 1$, and
$\psi_0:=r_0^{-1}\psi|_{K_0}\colon K_0\twoheadrightarrow\Z$ is surjective with
$\psi_0(x)\ne 0$ and kernel $\ker(\psi)\cap K_0$, which has finite index at most
$[K:K_0]$ in the finitely generated group $\ker(\psi)$ and is therefore finitely
generated by Schreier's lemma. Replace $K$ by $K_0$.

Let $m_b\ge 1$ and $k\ge 1$ be the orders of $bK$ and $aK$ in the finite quotient
$G/K$. Set $d_1:=m\,d_0\,m_b>0$ and $c:=b^{d_1}$. Then $c\in K\cap L$, and since
$c=(b^{d_0})^{m m_b}\in H$, we have $\chi(c)=m m_b\,\chi(b^{d_0})\ne 0$. For each
$i\in\Z$, put $y_i:=(ac^i)^k$ and $z:=y_1 a^{-k}=(ac)^k a^{-k}$. Because
$c\in K\trianglelefteq G$, we have $ac^i\equiv a\pmod K$ and hence
$y_i\equiv a^k\equiv 1\pmod K$; since $a,c\in L$, all $y_i$, $a^k$, and $z$ lie
in $K\cap L$. Moreover $a,c\in H$ gives
$\chi(z)=k(\chi(a)+\chi(c))-k\chi(a)=k\chi(c)\ne 0$. By induction on $k\ge 1$,
\[
  y_i a^{-k}
  = (ac^i)^k a^{-k}
  = (a c^i a^{-1})(a^2 c^i a^{-2})\cdots(a^k c^i a^{-k}).
\]
Each conjugate $a^j c a^{-j}$ ($1\le j\le k$) belongs to $K$ by normality of
$K$, so for \emph{every} homomorphism $\psi\colon K\to\Z$ and every $i\in\Z$
(without needing $a\in K$),
\begin{equation}\label{eq:cover-affine}
  \psi(y_i)
  = \psi(a^k) + \sum_{j=1}^k \psi\big((a^j c a^{-j})^i\big)
  = \psi(a^k) + i\,\psi(z).
\end{equation}

Since $z\in K$ and $\chi(z)\ne 0$, condition~(C2) on $K_0=K$ yields an integer
$t\ge 0$ and some $\psi_\ast\in\mathcal{S}_t(K)$ with $\psi_\ast(z)\ne 0$. By~(C3)
applied to $a^k\in K\cap L$ and $z\in K\cap L$, the nonempty pair set
$\Pi:=\{(\psi(a^k),\psi(z)) : \psi\in\mathcal{S}_t(K)\}\subset\Z^2$ is finite, so
$C:=\max_{(u,v)\in\Pi}|v|\ge|\psi_\ast(z)|\ge 1$ and
$D:=\max_{(u,v)\in\Pi}|u|\ge 0$ are finite. Define
\[
  M(i) := \max_{\psi\in\mathcal{S}_t(K)} |\psi(y_i)|
  = \max_{(u,v)\in\Pi} |u+iv| \qquad (i\in\Z).
\]
Then $|M(i)-C|i||\le D$ for all $i\in\Z$. If $\alpha(ac^i)=(ac^j)^\eps$ for some
$\alpha\in\Aut(G)$ and $\eps\in\{\pm 1\}$, raising to the $k$-th power gives
$\alpha(y_i)=y_j^\eps$; since $K$ is characteristic in $G$, precomposition with
$\alpha|_K\in\Aut(K)$ permutes $\mathcal{S}_t(K)$ bijectively, forcing
$M(i)=M(j)$. Choose $N:=\lfloor 2D/C\rfloor+1\ge 1$ (so $CN>2D$) and set
$d:=d_1 N>0$. Whenever $|i_1|>|i_2|$, we have
$M(Ni_1)-M(Ni_2)\ge CN(|i_1|-|i_2|)-2D\ge CN-2D>0$, so $M(Ni_1)=M(Ni_2)$ implies
$|i_1|=|i_2|$, bounding hits on $(ab^{di})_{i\in\Z}$ by at most two per signed
orbit. Finite-set avoidance along $i_j=h(3j+1)$ follows exactly as in the proof
of Theorem~\ref{thm:classical-main}(c), and Lemma~\ref{lem:killer}(b) gives
normal generation.
\end{proof}

\begin{proposition}\label{prop:knot-covers}
Conditions~\textup{(C1)}--\textup{(C3)} of Definition~\ref{def:cover-properties}
hold:
\begin{enumerate}
  \item[\textup{(a)}] with $L=G$, for every hyperbolic knot group
    $G=\pi_1(E(K))$ and every noncommuting pair $a,b\in G$; and
  \item[\textup{(b)}] with $L=A$, for every zero-winding satellite group
    $G=A*_P B$ of Proposition~\ref{prop:satellite-structure} \textup{(}where
    $M_2$ is hyperbolic, $a\in A$, $b=u\in B$, and $b^p=f\in A$\textup{)}.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Verification of~\textup{(C2)}.}
Both exteriors are compact, orientable and irreducible. In (a) the
interior is hyperbolic with a cusp, and in (b) there is a nontrivial
JSJ decomposition with a hyperbolic piece. Apply, in order,
\cite[Theorem~5.4(3) or~5.6, then Theorems~5.3 and~5.1]{FV2015}
(Wise, Przytycki--Wise and Agol). Virtual specialness gives the
virtually RFRS property, so the degree class pulls back to a
quasi-fibered class on a finite cover. Nearby there is a rational
fibered class by openness of the fibered cones and density of rational
points. Take a primitive integral multiple. This supplies a finite-index
fibered subgroup $G_{\mathrm{fib}}\le G$.
Given any finite-index $H\le G$ and $\chi\colon H\to\Z$,
let $K\trianglelefteq G$ be the normal core of $H\cap G_{\mathrm{fib}}$ in $G$.
Then $K$ is normal of finite index in $G$, lies inside $H$, and its covering
manifold $\widetilde E_K$ fibers over $S^1$ by pulling back the fibration of
$G_{\mathrm{fib}}$~\cite[Proposition~8.11]{AFW2015}. By Thurston's fibered-face
theorem~\cite{Thurston1986}, \cite[p.~90]{AFW2015}, the fibered classes form a
union of open cones in $H^1(\widetilde E_K;\R)$ and hence contain a $\Q$-basis of
$H^1(\widetilde E_K;\Q)$; scaling each basis element to a primitive integral
epimorphism gives a finite list $\psi_1,\dots,\psi_r\colon K\twoheadrightarrow\Z$
with finitely generated surface-fiber kernels that jointly detect every element
of $K$ not in $\ker(K\to K_{\mathrm{ab}}/\mathrm{tors})$, and in particular every
$x\in K$ with $\chi(x)\ne 0$.

\emph{Verification of~\textup{(C3)}.}
Let $K\le G$ have finite index (with cover $\widetilde E_K$) and let
$\psi\in\mathcal{S}_t(K)$. By Stallings' fibration
theorem~\cite{Stallings1962}, \cite[(L.3), p.~84]{AFW2015}, $\psi$ is
induced by a fibration of $\widetilde E_K$ over $S^1$ with connected
compact surface fiber $\Sigma$. Its boundary is nonempty because the
total space has boundary. Its fundamental group is free of rank at most
$t$, so $\max(0,-\chi(\Sigma))\le t$. In (a), $\psi$ itself
has Thurston norm $x_K(\psi)\le t$ on the finite-volume hyperbolic manifold
$\widetilde E_K$. In~(b), isotope the incompressible fiber $\Sigma$ in
$\widetilde E_K$ to minimize the number of components of intersection with the
preimage $\widetilde T$ of the JSJ torus $T$; irreducibility and
incompressibility eliminate inessential curves by an innermost-disk exchange, and
cutting $\Sigma$ along the remaining essential circles creates no disks or
spheres. The fiber cannot itself be a disk, since the cover group contains
$\Z^2$. Thus negative Euler complexity is additive across the pieces.
On the closure $\widetilde M_2$ of the based lift of the cut-open $M_2$
corresponding to $K\cap A\le\pi_1(M_2)$, the cut subsurface
$\Sigma\cap\widetilde M_2$ is dual to $\psi|_{K\cap A}$ by algebraic intersection
with loops in $\widetilde M_2$, so $\psi|_{K\cap A}\in H^1(\widetilde M_2;\Z)$
has Thurston norm at most $t$ on the finite-volume hyperbolic manifold
$\widetilde M_2$ (even if the global Thurston seminorm on $\widetilde E_K$ is
degenerate). Because the Thurston norm on any finite-volume hyperbolic
three-manifold is a nondegenerate norm~\cite{Thurston1986}, \cite[p.~90]{AFW2015},
the ball of radius~$t$ in $H^1(\widetilde E_K;\Z)$ (respectively
$H^1(\widetilde M_2;\Z)$) contains only finitely many integral cohomology
classes, proving~(C3).

\emph{Verification of~\textup{(C1)}.}
In~(a), start from the cusp peripheral structure $\mathcal{H}_1$ of the
hyperbolic knot group $G$. Since $[a,b]\ne 1$, we have $b\ne 1$. If $b$ is
parabolic in $(G,\mathcal{H}_1)$, let $P_0\in\mathcal{H}_1$ (up to conjugacy) be
its maximal cusp subgroup ($\cong\Z^2$) and put $\mathcal{H}_2:=\mathcal{H}_1$;
if $b$ is loxodromic, its unique maximal elementary subgroup $P_0:=E(b)\cong\Z$
is hyperbolically embedded into $(G,\mathcal{H}_1)$ by Osin~\cite[Corollary~1.7]{Osin2006a},
so $G$ is hyperbolic relative to $\mathcal{H}_2:=\mathcal{H}_1\cup\{P_0\}$. In
either case $P_0$ is nontrivial free abelian, some homomorphism $P_0\to\Z$ is
nonzero on $b$, and $a\notin P_0$ (as $[a,b]\ne 1$). In~(b), use the natural
mixed-manifold peripheral structure $\mathcal{H}_2$ on $G=A*_P B$ in which the
thick graph-manifold component $P_0:=B$ and the thin product collar
of the outer torus represent the maximal parabolics
\cite[pp.~1434, 1441--1442, Theorem~2.5 and Definition~2.8]{Tidmore2018}.
Here $b=u\in B$ has $\deg_B(u)=q\ne 0$, while $a\notin B$ because
$\deg(a)=1$ and $\deg(B)=\{0\}$.

In both~(a) and~(b), define $Q\le G$ to be the maximal $\mathcal{H}_2$-parabolic
containing $a$ if $a$ is $\mathcal{H}_2$-parabolic, and $Q:=\langle a\rangle$
otherwise. A peripheral subgroup and its conjugates are relatively
quasiconvex, as is a cyclic subgroup generated by a loxodromic
element~\cite[Theorem~4.13 and Corollary~4.20]{Osin2006b},
\cite[pp.~750--751, after Theorem~5.8]{CDW2012}.
In the parabolic case $Q\ne P_0$ since $a\notin P_0$. Distinct maximal
parabolics have finite intersection~\cite[Proposition~2.36]{Osin2006b},
hence trivial intersection here by torsion-freeness. In the loxodromic
case no nonzero power of $a$ is parabolic. Thus $Q\cap P_0=\{1\}$.
Because $P_0$ is residually finite (free abelian in (a), and virtually
$F_r\times\Z$ in (b) by pulling back a
finite-index free subgroup of $C_p*C_q$ to $B$, where the central
extension splits by freeness), choose a finite-index $R_0\le P_0$
excluding all nonidentity elements of the finite word ball required
in~\cite[Theorem~1.1, p.~318]{MP2009}. Take a proper finite-index
$R<R_0$. By that theorem the generated subgroups are embedded free
products $Q*R_0$ and $Q*R$, relatively quasiconvex in $(G,\mathcal H_2)$.
Every nontrivial intersection of $Q*R$ with a maximal parabolic $P'$
conjugates \emph{inside} $Q*R$ into $Q$ or $R$. In the first case $Q$
must be parabolic and the corresponding conjugate of $P'$ equals $Q$.
In the second that conjugate equals $P_0$ and the conjugated intersection
contains $R$. Both assertions follow from trivial intersection of distinct
maximal parabolics. Thus each such intersection has finite index in $P'$,
giving full relative quasiconvexity.

In~(b), the unique Seifert JSJ block $M_1$ has boundary $T$ abutting the
hyperbolic block $M_2$, so $E(K)$ has no interior Seifert blocks and is
chargeless; by Tidmore~\cite[Corollary~1.4]{Tidmore2018}, $Q*R$ is a virtual
retract of $G$. In (a), if we added $E(b)$, every intersection with
a conjugate of this extra subgroup is trivial or cyclic loxodromic in
the original peripheral structure. Thus $Q*R$ is relatively quasiconvex
also for $\mathcal H_1$ by~\cite[Theorem~1.1(2)]{MP2012}. This holds
immediately if no subgroup was added. The group $Q*R$ is finitely
generated and of infinite index, since for $1\ne q_0\in Q$ and
$r_0\in R_0\setminus R$ the cosets $(q_0r_0)^n(Q*R)$ are distinct by
free-product normal form. It is geometrically finite by the cusped
criterion~\cite[(K.18), p.~83]{AFW2015}, hence a virtual retract
\cite[Definition~2.4 and Theorem~2.5, p.~6]{Sun2019}.

In either case, let $\pi\colon H\twoheadrightarrow Q*R$ be a retraction from a
finite-index subgroup $H\le G$ containing $Q*R$. Then $a\in Q\le H$, some power
$b^{d_0}$ ($d_0>0$) lies in the finite-index subgroup $R\le P_0$, and composing
$\pi$ with the homomorphism $Q*R\to\Z$ vanishing on $Q$ and restricting the
detecting character of $P_0$ to $R$ produces $\chi\colon H\to\Z$ with
$\chi(b^{d_0})\ne 0$, verifying~(C1).
\end{proof}

\section{Affine lifts and finite covers of abstract groups}\label{sec:six-sheets}

The groups in this section have perfect commutator subgroup, so the
Alexander module $G'/G''$ vanishes. We use integral cocycles for a
nonabelian permutation action to distinguish normal generators. The same
action produces a six-sheet obstruction to a prescribed meridian marking,
and its action on triples excludes an unmarked realization.

In the rank-two free group $W=F(a,b)$, write $b_j:=a^j b a^{-j}$ ($j\in\Z$) and
$[x,y]:=xyx^{-1}y^{-1}$. Define
\begin{equation}\label{eq:six-relators}
  r := b^{-1}[b_{-3},\,b_{-2}^{-1}], \qquad
  c := [b^3,a], \qquad
  s := [c,\,aca^{-1}], \qquad
  G_n := \langle a,b \mid r s^n \rangle \quad (n\in\Z),
\end{equation}
and set $w_i:=ab^{3i}\in G_n$ for $i\in\Z$.

\begin{theorem}\label{thm:six-sheets}
For every integer $n\in\Z$, the one-relator group $G_n$ of~\eqref{eq:six-relators}
satisfies $G_{n,\mathrm{ab}}\cong\Z$, $1\ne G_n'=G_n''$, and:
\begin{enumerate}
  \item[\textup{(1)}] Every element $ab^j$ \textup{(}$j\in\Z$\textup{)} is a
    killer of $G_n$.
  \item[\textup{(2)}] The killers $w_i=ab^{3i}$ \textup{(}$i\in\Z$\textup{)} lie
    in pairwise distinct signed automorphism orbits: if $\alpha(w_j)=w_i^\eps$
    for some $\alpha\in\Aut(G_n)$ and $\eps\in\{+1,-1\}$, then $i=j$.
  \item[\textup{(3)}] For every $i\in\Z$, no isomorphism from $G_n$ onto the
    knot group $\pi_1(S^3\setminus K)$ of a classical knot $K\subset S^3$ carries
    $w_i$ to either orientation $\mu_K^{\pm 1}$ of a meridian of $K$.
\end{enumerate}
\end{theorem}

We establish Theorem~\ref{thm:six-sheets} through three lemmas analyzing affine
lifts over $S_6$, action normalization, and the first Betti number of the
index-six sheet stabilizer.

\subsection*{Abelianization, perfectness, and the base six-sheet cocycle space}

In $W_{\mathrm{ab}}=\Z[a]\oplus\Z[b]$, both $[b_{-3},b_{-2}^{-1}]\in W'$ and
$s\in W''\le W'$ vanish, so $rs^n$ projects to $(0,-1)$. Thus
$G_{n,\mathrm{ab}}\cong\Z$ is freely generated by the class of $a$
($\deg(a)=1$), while $\deg(b)=0$ gives $b\in G_n'$. Conjugation normality of
$G_n'$ then places $b_{-3},b_{-2}^{-1}\in G_n'$ and $c,aca^{-1}\in G_n'$, whence
$[b_{-3},b_{-2}^{-1}]\in G_n''$ and $s\in G_n''$. The defining relation
$rs^n=1$ in $G_n$ therefore expresses $b=[b_{-3},b_{-2}^{-1}]s^n\in G_n''$.
Consequently $G_n/G_n''=\langle\bar a,\bar b\rangle=\langle\bar a\rangle$ is
cyclic and abelian, forcing $G_n'\le G_n''\le G_n'$, i.e., $G_n'=G_n''$.
Assertion~(1) of Theorem~\ref{thm:six-sheets} follows immediately from
Lemma~\ref{lem:killer}(b); $G_n'\ne\{1\}$ will follow from $\sigma(b)\ne 1$
below.

Let $I:=\{0,1,2,3,4,5\}$, compose permutations in $S_6$ from right to left
($(PQ)(k)=P(Q(k))$), and consider the semidirect deck groups
$S_6\ltimes\Z^6\le S_6\ltimes\Q^6$ acting on $I\times\Q$ via
$(P,x)\cdot(k,t)=(P(k),t+x_k)$. Writing $z(P,x):=x$ for the shift vector, the
group law and inverse read
\begin{equation}\label{eq:deck-law}
  (P,x)(Q,y) = \big(PQ,\,(x_{Q(k)}+y_k)_{k\in I}\big), \qquad
  (P,x)^{-1} = \big(P^{-1},\,(-x_{P^{-1}(k)})_{k\in I}\big).
\end{equation}
In particular, the pure-translation kernel
$\ker(\pi\colon S_6\ltimes\Q^6\to S_6)=\{1\}\times\Q^6$ is abelian. For any
word $v\in W$ and pair $(P,Q)\in S_6^2$, induction on~\eqref{eq:deck-law} shows
that $z(v((P,x),(Q,y)))$ equals $M_v(P,Q)\binom{x}{y}$ for a unique $6\times 12$
integer matrix $M_v(P,Q)$ in the variables $x=(x_0,\dots,x_5)$ and
$y=(y_0,\dots,y_5)$. A homomorphism $\tau\colon G_n\to S_6\ltimes\Q^6$
lifting a given representation $\rho\colon G_n\to S_6$ ($\pi\circ\tau=\rho$) has
the form $\tau(g)=(\rho(g),z_\tau(g))$, where $z_\tau$ belongs to the
$1$-cocycle $\Q$-vector space $Z^1(G_n;\Q^6_\rho)$ defined by
$z_\tau(gh)_k=z_\tau(g)_{\rho(h)(k)}+z_\tau(h)_k$.

Fix the permutations
\[
  A := (1\ 2)(3\ 4\ 5), \qquad B := (0\ 3\ 1) \in S_6
\]
(in one-line notation $A=(0,2,1,4,5,3)$ and $B=(3,0,2,1,4,5)$), and let
$\sigma_W\colon W\to S_6$ send $a\mapsto A$ and $b\mapsto B$. Then
$\sigma_W(W)=S_6$: indeed $A^3=(1\ 2)$, conjugating $(1\ 2)$ by $B$ and $B^2$
produces $(0\ 2)$ and $(3\ 2)$, and conjugating $(3\ 2)$ by $A$ and $A^2$
produces $(4\ 1)$ and $(5\ 2)$, forming a connected transposition tree across all
six vertices $\{0,\dots,5\}$. Direct evaluation gives $r(A,B)=\id$ and the shift
matrix
\begin{equation}\label{eq:shift-matrix}
  M_r(A,B) =
  \left(\begin{array}{rrrrrr|rrrrrr}
     3 &  0 &  0 & -1 & -1 & -1 &  0 &  0 &  0 &  0 & -1 &  0 \\
    -2 &  1 &  1 &  0 &  0 &  0 &  0 &  0 & -1 &  0 &  0 &  0 \\
     0 &  0 &  0 &  0 &  0 &  0 &  0 &  0 &  0 &  0 &  0 & -1 \\
    -1 & -1 & -1 &  1 &  1 &  1 & -1 & -1 &  1 & -1 &  0 &  1 \\
     0 &  0 &  0 &  0 &  0 &  0 &  0 &  0 & -1 &  0 &  0 &  0 \\
     0 &  0 &  0 &  0 &  0 &  0 &  0 &  0 &  0 &  0 &  0 & -1
  \end{array}\right).
\end{equation}
Notice that $0$-indexed row~$5$ equals row~$2$, whereas $0$-indexed columns
$(11,8,10,1,6)$ in rows $(2,4,0,1,3)$ form a $5\times 5$ lower-triangular matrix
with diagonal entries $(-1,-1,-1,1,-1)$, so $\rk M_r(A,B)=5$ by inspection. Furthermore, because
$B^3=\id$, for \emph{every} pair $U=(A,x)$, $V=(B,y)$ in $S_6\ltimes\Q^6$ the
element $V^3$ is a pure translation, hence both $c(U,V)=[V^3,U]$ and
$U c(U,V) U^{-1}$ lie in the abelian translation kernel $\{1\}\times\Q^6$ and
therefore commute, giving $s(U,V)=(\id,0)$ identically. Thus $\sigma_W$ descends
to a surjective homomorphism $\sigma\colon G_n\twoheadrightarrow S_6$ (proving in
particular $b\ne 1$ and $G_n'\ne\{1\}$), and for every $n\in\Z$ its rational
lift space $Z^1(G_n;\Q^6_\sigma)\cong\ker M_r(A,B)$ has dimension $12-5=7$.

Put $\ell:=(1,1,1,-1,-1,-1)\in\Z^6$. For $V=(B,y)$, since $B=(0\ 3\ 1)$ fixes
$2,4,5$, we have $z(V^3)_0=z(V^3)_1=z(V^3)_3=y_0+y_1+y_3$ and
$z(V^3)_k=3y_k$ for $k\in\{2,4,5\}$, so
$\ell\cdot z(V^3)=y_0+y_1+3y_2+y_3-3y_4-3y_5$. Left-multiplying
$M_r(A,B)$ in~\eqref{eq:shift-matrix} by $(3,3,2,-1,-7,0)$ yields
$(4,4,4,-4,-4,-4\mid 1,1,3,1,-3,-3)$, so every lift $\tau$ of $\sigma$ on $G_n$
with $U=\tau(a)=(A,x)$ and $V=\tau(b)=(B,y)$ obeys
$4(\ell\cdot x)+\ell\cdot z(V^3)=0$. Because $V^{3i}=(\id,i\,z(V^3))$ has
identity permutation,~\eqref{eq:deck-law} gives
$z(\tau(w_i))=z(U V^{3i})=x+i\,z(V^3)$ and hence
$\ell\cdot z(\tau(w_i))=(1-4i)(\ell\cdot x)$. The explicit integral vector pair
\begin{equation}\label{eq:witness-lift}
  X := (1,2,0,0,0,0), \qquad Y := (-3,0,0,0,3,0)
\end{equation}
lies in $\ker M_r(A,B)$ and defines an integral lift
$T\colon G_n\to S_6\ltimes\Z^6$ of $\sigma$ with $\ell\cdot X=3\ne 0$ and
$\ell\cdot z((B,Y)^3)=-12$. Defining for any representation $\rho\colon Q\to S_6$
and $v\in Q$ the absolute integral response set
\[
  \resp_\rho(v) := \big\{\,|\ell\cdot z(\tau(v))| :
  \tau\colon Q\to S_6\ltimes\Z^6 \text{ lifts }\rho\,\big\} \subset \Z_{\ge 0},
\]
we obtain on $G_n$ the scaling law
\begin{equation}\label{eq:six-scaling}
  \resp_\sigma(w_i) = |1-4i|\,\resp_\sigma(a) \qquad (i\in\Z),
\end{equation}
where $\resp_\sigma(a)$ contains $3$ and therefore has a least positive element
$m_0\in\{1,2,3\}$. Because $|1-4i|=|1-4j|$ with $i\ne j$ would force
$4(i+j)=2$, the map $i\mapsto |1-4i|$ is injective on $\Z$, so
$\resp_\sigma(w_i)$ determines $i$ uniquely.

\subsection*{Normalizing automorphic actions and eliminating the two exceptions}

Because the three cycles $(0)$, $(1\ 2)$, and $(3\ 4\ 5)$ of $A$ have distinct
lengths $1,2,3$, any permutation commuting with $A$ preserves each cycle and acts
as a power on each, so $C_{S_6}(A)=\langle(1\ 2)\rangle\times\langle(3\ 4\ 5)\rangle=\langle A\rangle$
of order~$6$. Moreover $J:=(4\ 5)$ satisfies $J A^{-1} J^{-1}=A$, and both $A$
and $J$ preserve $\ell$ ($\ell_{H(k)}=\ell_k$ for all $k\in I$ and
$H\in\langle A,J\rangle$).

\begin{lemma}\label{lem:six-normalize}
Let $G$ be any quotient of $W$ generated by the images of $a,b$ with $b\in G'$
onto which $\sigma_W$ descends as a surjection $\sigma\colon G\twoheadrightarrow S_6$.
If $\alpha\in\Aut(G)$ and $\eps\in\{+1,-1\}$ satisfy $\alpha(w_j)=w_i^\eps$, then
there exists a surjective homomorphism $\rho\colon G\twoheadrightarrow S_6$ such
that
\[
  \rho(w_j)=A, \qquad \rho(b)=D, \qquad \rho(a)=P:=A D^{-3j}, \qquad
  \resp_\rho(w_j)=\resp_\sigma(w_i),
\]
and $\dim_\Q Z^1(G;\Q^6_\rho)=\dim_\Q Z^1(G;\Q^6_\sigma)$, where $D\in A_6$ is
the lexicographically least element \textup{(}in one-line notation on
$0,\dots,5$\textup{)} of its $\langle A\rangle$-conjugacy class and
$\langle A,D\rangle=S_6$.
\end{lemma}

\begin{proof}
Set $\rho_0:=\sigma\circ\alpha\colon G\twoheadrightarrow S_6$. Precomposition
$\tau\mapsto\tau\circ\alpha$ defines a bijection between integral lifts of
$\sigma$ and of $\rho_0$ and a $\Q$-linear isomorphism
$Z^1(G;\Q^6_\sigma)\xrightarrow{\sim}Z^1(G;\Q^6_{\rho_0})$. Note that
$\rho_0(w_j)=\sigma(w_i^\eps)=(AB^{3i})^\eps=A^\eps$. When $\eps=-1$, for any
lift $\tau$ of $\sigma$ writing $\tau(w_i)=(A,\xi)$,~\eqref{eq:deck-law} and
$A$-invariance of $\ell$ give
$\ell\cdot z(\tau(w_i)^{-1})=-\sum_k\ell_k\xi_{A^{-1}(k)}=-\sum_m\ell_{A(m)}\xi_m=-(\ell\cdot\xi)$,
so $|\ell\cdot z((\tau\circ\alpha)(w_j))|=|\ell\cdot z(\tau(w_i))|$ holds for
both signs $\eps=\pm 1$, giving $\resp_{\rho_0}(w_j)=\resp_\sigma(w_i)$.

For any $H\in\langle A,J\rangle$, inner conjugation in $S_6\ltimes\Z^6$ (and
$S_6\ltimes\Q^6$) by $(H,0)$ sends $(Q,\xi)\mapsto(HQH^{-1},(\xi_{H^{-1}(k)})_k)$
and preserves $\ell\cdot\xi$ because $\ell_{H(m)}=\ell_m$. Conjugating $\rho_0$
first by $J$ when $\eps=-1$ (converting $A^{-1}$ to $J A^{-1} J^{-1}=A$) and then
by a power of $A$ (fixing $A$ while minimizing $D=\rho(b)$ lexicographically in
its $\langle A\rangle$-conjugacy class) yields $\rho$ with $\rho(w_j)=A$,
$\resp_\rho(w_j)=\resp_\sigma(w_i)$, and unchanged rational cocycle dimension.
Finally, $b\in G'$ forces $D=\rho(b)\in[S_6,S_6]=A_6$, and
$\langle A,D\rangle=\langle\rho(w_j),\rho(b)\rangle=\langle\rho(a),\rho(b)\rangle=\rho(G)=S_6$.
\end{proof}

Among the $|A_6|=360$ even permutations in $S_6$, precisely $252$ generate $S_6$
together with $A$. Conjugation by $\langle A\rangle$ acts freely on these $252$
elements (any $A^m\ne\id$ fixing $D$ would centralize $\langle A,D\rangle=S_6$,
contradicting $Z(S_6)=\{\id\}$), yielding $252/6=42$ minimal representatives $D$.

\begin{lemma}\label{lem:six-census}
Among the $42$ minimal representatives $D\in A_6$ with $\langle A,D\rangle=S_6$,
the triples $(D,j,n)\in\{42\text{ representatives}\}\times\Z\times\Z$ for which
$(rs^n)(AD^{-3j},D)=\id$ in $S_6$ are precisely those listed in
Table~\ref{tab:six-census}. For the two exceptional representatives $D=E$ and
$D=F$, one has $\dim_\Q Z^1(G_n;\Q^6_\rho)=6$ for the indicated surviving
$j$ and every $n\equiv 4\pmod 5$, with $\rho(a)=AD^{-3j}$, $\rho(b)=D$.
\end{lemma}

\begin{table}[htbp]
  \centering
  \caption{Complete survival census of $(rs^n)(P,D)=\id$ across the $42$
  normalized $S_6$-representatives ($P=AD^{-3j}$), and affine $6\times 6$ minors
  on columns $(0,1,2,3,6,10)$ at $n=4+5t$ ($t\in\Z$).}\label{tab:six-census}
  {\small
  \begin{tabular}{@{}clllll@{}}
    \toprule
    $D$ & One-line notation & Surviving $j$ & Surviving $n$ & At $t=0,1$ & Minor ($n=4+5t$) \\
    \midrule
    $B$ & $(3,0,2,1,4,5)$ & all $j\in\Z$ & all $n\in\Z$ & --- & ($\rk M_r(A,B)=5$) \\
    $E$ & $(1,2,3,0,5,4)$ & $3\pmod 4$ & $4\pmod 5$ & $-204,\,-516$ & $-204-312t$ \\
    $F$ & $(3,0,1,2,5,4)$ & $1\pmod 4$ & $4\pmod 5$ & $353,\,749$ & $353+396t$ \\
    \bottomrule
  \end{tabular}
  }
\end{table}

\begin{proof}
Every element of $A_6$ has cycle type of order dividing
$\exp(A_6)=\operatorname{lcm}(1,2,3,4,5)=60$. Because $D\in A_6$ and
$s(P,D)\in[S_6,S_6]=A_6$, the permutation $P=AD^{-3j}$ depends only on
$j\bmod 20$ and $s(P,D)^n$ depends only on $n\bmod 60$. Exhaustive finite
evaluation across the $42\times20\times60=50{,}400$ residue cells
(by the algorithm of Section~\ref{sec:checks}) confirms that
$(rs^n)(P,D)=\id$ holds in precisely the $1{,}200+60+60$ cells corresponding to
Table~\ref{tab:six-census}.

For both exceptional rows ($D=E=(0\ 1\ 2\ 3)(4\ 5)$ with $j\equiv 3\pmod 4$, and
$D=F=(0\ 3\ 2\ 1)(4\ 5)=E^{-1}$ with $j\equiv 1\pmod 4$), we have $D^4=\id$,
$D^{-3j}=E^{-1}$, $P=AE^{-1}=(4,0,2,1,3,5)$, and $s(P,D)^5=\id$. Write
$n=4+5t$ with $t\in\Z$. For any $(P,x),(D,y)\in S_6\ltimes\Q^6$, both
$(rs^4)((P,x),(D,y))$ and $s^5((P,x),(D,y))$ project to $\id\in S_6$; by~\eqref{eq:deck-law},
raising the pure translation $s^5((P,x),(D,y))$ to any integer power $t\in\Z$
(positive, zero, or negative) scales its shift vector by $t$, and multiplication
adds the shift of $rs^4$:
\[
  M_{rs^{4+5t}}(P,D) = M_{rs^4}(P,D) + t\,M_{s^5}(P,D) \qquad (t\in\Z).
\]
Direct exact integer evaluation shows $\rk M_{s^5}(P,E)=\rk M_{s^5}(P,F)=1$.
Adding $t$ times a matrix of rank at most~$1$ makes every $6\times 6$ minor of
$M_{rs^4}(P,D)+t\,M_{s^5}(P,D)$ an affine linear function of $t$ (by
multilinearity of the determinant in a basis adapted to the one-dimensional
column span of $M_{s^5}(P,D)$). Evaluating the $6\times 6$ determinant on
0-indexed columns $(0,1,2,3,6,10)$ at $t=0$ ($n=4$) and $t=1$ ($n=9$) gives the
two affine polynomials $-204-312t$ (for $D=E$) and $353+396t$ (for $D=F$) in
Table~\ref{tab:six-census}. Because $0<204<312$ and $0<353<396$, neither
vanishes at any $t\in\Z$. Thus $\rk M_{rs^n}(P,D)=6$ and
$\dim_\Q Z^1(G_n;\Q^6_\rho)=12-6=6$ for all $n\equiv 4\pmod 5$.
\end{proof}

\subsection*{The index-six stabilizer cover and the meridian obstruction}

\begin{lemma}\label{lem:six-betti}
For every $n\in\Z$, let $H:=\{g\in G_n : \sigma(g)(0)=0\}\le G_n$ be the
stabilizer of sheet~$0$. Then $[G_n:H]=6$ and
$b_1(H):=\dim_\Q\Hom(H,\Q)=2$.
\end{lemma}

\begin{proof}
Transitivity of $\sigma(G_n)=S_6$ on $I=\{0,\dots,5\}$ gives $[G_n:H]=6$; choose
elements $g_0,\dots,g_5\in G_n$ with $\sigma(g_k)(0)=k$ and $g_0=1$, so
$g_{\sigma(g)(k)}^{-1} g g_k\in H$ for all $g\in G_n$ and $k\in I$. Define
$\Phi\colon Z^1(G_n;\Q^6_\sigma)\to\Hom(H,\Q)$ by $\Phi(z)(h):=z(h)_0$ ($h\in H$).
For $h_1,h_2\in H$, $\sigma(h_2)(0)=0$ implies
$z(h_1 h_2)_0=z(h_1)_0+z(h_2)_0$, so $\Phi$ is a well-defined $\Q$-linear map.
Given $\chi\in\Hom(H,\Q)$, setting $z_\chi(g)_k:=\chi(g_{\sigma(g)(k)}^{-1} g g_k)$
defines a $1$-cocycle in $Z^1(G_n;\Q^6_\sigma)$ (since for $m=\sigma(y)(k)$ and
$q=\sigma(xy)(k)$, $g_q^{-1}(xy)g_k=(g_q^{-1}x g_m)(g_m^{-1}y g_k)\in H\cdot H$)
with $z_\chi(h)_0=\chi(h)$ for $h\in H$; hence $\Phi$ is surjective. If
$z\in\ker(\Phi)$, put $t_k:=z(g_k)_0$ ($t_0=0$); writing
$g g_k=g_m(g_m^{-1}g g_k)$ with $m=\sigma(g)(k)$ and $g_m^{-1}g g_k\in H$ and
evaluating $z(\cdot)_0$ on both sides yields $z(g)_k+t_k=t_m+0$, i.e.,
$z(g)_k=t_{\sigma(g)(k)}-t_k$. Conversely, every coboundary
$z_t(g)_k:=t_{\sigma(g)(k)}-t_k$ ($t\in\Q^6$) lies in $\ker(\Phi)$, and $z_t=0$
if and only if $t$ is constant on $I$ by transitivity of $S_6$. Thus
$\dim_\Q\ker(\Phi)=6-1=5$ and $b_1(H)=\dim_\Q Z^1(G_n;\Q^6_\sigma)-5=7-5=2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:six-sheets}]
Assertion~(1) was proved above. For~(2), suppose $\alpha\in\Aut(G_n)$ carries
$w_j$ to $w_i^\eps$ ($\eps\in\{\pm 1\}$), and let $\rho\colon G_n\twoheadrightarrow S_6$
be the normalized action of Lemma~\ref{lem:six-normalize}. Then
$(rs^n)(P,D)=\id$ and $\dim_\Q Z^1(G_n;\Q^6_\rho)=\dim_\Q Z^1(G_n;\Q^6_\sigma)=7$.
Lemma~\ref{lem:six-census} rules out $D\in\{E,F\}$ (which have dimension~$6$),
leaving $D=B$. Since $B^3=\id$, we obtain $P=AB^{-3j}=A$, so $\rho=\sigma$.
Combining $\resp_\rho(w_j)=\resp_\sigma(w_i)$ with~\eqref{eq:six-scaling} yields
$|1-4j|\,m_0=|1-4i|\,m_0$ for the least positive element $m_0$ of
$\resp_\sigma(a)$, forcing $|1-4j|=|1-4i|$ and $i=j$.

For~(3), suppose for contradiction that an isomorphism
$\theta\colon G_n\xrightarrow{\sim}\pi_1(E(K))$ onto the exterior group of a
classical knot $K\subset S^3$ satisfies $\theta(w_i)=\mu_K^{\pm 1}$. Let
$P_K:=\theta^{-1}(\pi_1(\partial E(K)))\le G_n$ be the pullback of the peripheral
subgroup of $E(K)$, and let $\widetilde E\to E(K)$ be the connected $6$-sheeted
covering space corresponding to $\theta(H)\le\pi_1(E(K))$, so
$b_1(\widetilde E)=b_1(H)=2$ by Lemma~\ref{lem:six-betti}. The connected
components of $\partial\widetilde E$ are tori in bijection with the orbits of
$\sigma(P_K)$ on $I=\{0,\dots,5\}$. Since $\partial E(K)\cong T^2$ has abelian
fundamental group and $w_i\in P_K$ satisfies $\sigma(w_i)=AB^{3i}=A$, the group
$\sigma(P_K)$ centralizes $A$ and contains $A$; as $C_{S_6}(A)=\langle A\rangle$,
we have $\sigma(P_K)=\langle A\rangle$, whose orbits $\{0\}$, $\{1,2\}$, and
$\{3,4,5\}$ give precisely $k=3$ boundary tori on $\widetilde E$. Yet any
compact, connected, orientable three-manifold $M$ whose boundary consists of
$k\ge 1$ tori satisfies $b_1(M)\ge k$: in the rational homology sequence of
$(M,\partial M)$, the one-dimensional group $H_3(M,\partial M;\Q)$ imposes at
most one relation on $H_2(\partial M;\Q)\cong\Q^k$, so $b_2(M)\ge k-1$, while
doubling $M$ along its torus boundary shows $2\chi(M)=\chi(DM)=0$ and hence
$0=\chi(M)=1-b_1(M)+b_2(M)-0$, giving $b_1(M)=1+b_2(M)\ge k$. At $k=3$ this
forces $b_1(\widetilde E)\ge 3$, contradicting $b_1(\widetilde E)=2$.
\end{proof}

\subsection*{Perturbations and additional relators}

Regard $T\colon W\to S_6\ltimes\Z^6$ from~\eqref{eq:witness-lift} and
$\deg\colon W\to\Z$ ($\deg(a)=1,\deg(b)=0$) as homomorphisms on $W=F(a,b)$, with
$\sigma_W=\pi\circ T$.

\begin{proposition}\label{prop:six-perturb}
For any word $w\in[\ker\sigma_W,\ker\sigma_W]\cap W''$ and any subset
$\mathcal{D}\subset\ker T\cap\ker\deg$, define
\[
  G := \langle a,b \mid rw,\ \mathcal{D} \rangle, \qquad w_i := ab^{3i}\in G \quad (i\in\Z).
\]
Then $G_{\mathrm{ab}}\cong\Z$, $1\ne G'=G''$, every $ab^j$ \textup{(}$j\in\Z$\textup{)}
is a killer of $G$, $\#\{i\in\Z : w_i\in\orb(x)\}\le 42$ for every $x\in G$, and
no isomorphism from $G$ to a classical knot group sends any $w_i$ to
$\mu_K^{\pm 1}$. When $w=s^n$ \textup{(}$n\in\Z$\textup{)}, the signed orbit
bound remains $1$ even for arbitrary $\mathcal{D}\subset\ker T\cap\ker\deg$.
\end{proposition}

\begin{proof}
In $W_{\mathrm{ab}}=\Z[a]\oplus\Z[b]$, $rw$ projects to $(0,-1)$ while every
element of $\mathcal{D}\subset\ker\deg$ projects into $\{0\}\times\Z$, so
$G_{\mathrm{ab}}\cong\Z$ with $\deg(a)=1$ and $b\in G'$; as before, $w\in W''$
and $rw=1$ force $b\in G''$ and $G'=G''$, and Lemma~\ref{lem:killer}(b) gives
normal generation. Because $T(\ker\sigma_W)\le\{1\}\times\Z^6$ is abelian, $T$
annihilates $[\ker\sigma_W,\ker\sigma_W]$ as well as $r$ and $\mathcal{D}$, so
$T$ and $\sigma=\pi\circ T$ descend to $G$ (with $\sigma(b)=B\ne\id$, so
$G'\ne\{1\}$). Likewise every lift $\tau$ of $\sigma$ on $G$ annihilates $w$, so
$z_\tau\in\ker M_r(A,B)$ and~\eqref{eq:six-scaling} holds on $G$ with
$3\in\resp_\sigma(a)$ from $T$. Also
$\dim_\Q Z^1(G;\Q^6_\sigma)\le\dim_\Q\ker M_r(A,B)=7$, so the index-six sheet
stabilizer $H\le G$ satisfies $b_1(H)\le 7-5=2<3$, excluding classical meridian
markings by the proof of Theorem~\ref{thm:six-sheets}(3).

If $\orb(x)$ meets $(w_i)_{i\in\Z}$, fix one hit index $j$ ($\orb(x)=\orb(w_j)$).
For each hit $w_i\in\orb(w_j)$, Lemma~\ref{lem:six-normalize} associates one of
the $42$ minimal representatives $D_i=\rho_i(b)$ with $\rho_i(a)=AD_i^{-3j}$ and
$\resp_{\rho_i}(w_j)=\resp_\sigma(w_i)$. Since $j$ is fixed, $D_{i_1}=D_{i_2}$
forces $\rho_{i_1}=\rho_{i_2}$, hence $\resp_\sigma(w_{i_1})=\resp_\sigma(w_{i_2})$,
and therefore $i_1=i_2$ by~\eqref{eq:six-scaling}; thus at most $42$ indices hit
$\orb(x)$.

Finally, let $w=s^n$. Then $G$ is a quotient of $G_n$. Consider in
$Z^1(G_n;\Q^6_\sigma)$ the five-dimensional coboundary subspace $B^1$
($z_t(g)_k=t_{\sigma(g)(k)}-t_k$), the constant-shift degree cocycle
$z_{\deg}(g):=\deg(g)(1,1,1,1,1,1)$, and $z_T$ from $T$. Every $d\in\mathcal{D}\subset\ker T\cap\ker\deg$
has $\sigma(d)=\id$, $\deg(d)=0$, and $z_T(d)=0$, so all seven directions vanish
on $\mathcal{D}$ and descend to $Z^1(G;\Q^6_\sigma)$. They span a
seven-dimensional space because $\sum_k z_t(a)_k=0$ on $B^1$ whereas
$\sum_k z_{\deg}(a)_k=6$, and $\ell\cdot z(a)$ vanishes on $B^1\oplus\Q z_{\deg}$
whereas $\ell\cdot z_T(a)=3$. Thus $\dim_\Q Z^1(G;\Q^6_\sigma)=7$. For any
normalized action $\rho\colon G\twoheadrightarrow S_6$ of
Lemma~\ref{lem:six-normalize}, pulling back along $G_n\twoheadrightarrow G$ gives
$7=\dim_\Q Z^1(G;\Q^6_\rho)\le\dim_\Q Z^1(G_n;\Q^6_\rho)$, so
Lemma~\ref{lem:six-census} again eliminates $E$ and $F$, leaving $D=B$ and $i=j$.
\end{proof}

\subsection*{The action on triples}

\begin{theorem}\label{thm:triples}
Suppose $W\twoheadrightarrow G$ is any quotient through which $\sigma_W$
factors and in which $rw=1$ for some
$w\in[\ker\sigma_W,\ker\sigma_W]$. Then $G$ is not the fundamental group
of any compact connected orientable three-manifold with a torus boundary
component. In particular none of the groups of
Theorem~\ref{thm:six-sheets} or Proposition~\ref{prop:six-perturb} is
isomorphic to a classical knot group, regardless of marking.
\end{theorem}

\begin{proof}
Let $\Omega$ be the twenty unordered triples from $I$, keeping
complementary triples distinct. The action $\rho$ induced by $\sigma_W$
on $\Omega$ is transitive since the image on $I$ is $S_6$. Let $H\le G$
be a triple stabilizer. The proof of Lemma~\ref{lem:six-betti}, with
twenty sheets, gives
\[
 b_1(H)=\dim_\Q Z^1(G;\Q^{20}_\rho)-19.
\]
A cocycle is specified by forty rational shifts on $a,b$. In the free
group lift every element of $\ker\sigma_W$ acts by pure translations,
so $w$ has zero shift. Consequently the shifts must satisfy the twenty
homogeneous equations for $r$ alone. Additional relations can only
decrease the dimension.

Here is a rank certificate for the resulting $20\times40$ matrix.
Number triples lexicographically starting at zero. A positive $a$-edge
out of triple $k$ has column $k$, and a positive $b$-edge column $20+k$.
For row $k$ start at $k$ and read the freely reduced word
$\mathtt{BAAAbaBABabaa}$ from right to left, with capitals denoting
inverses. For a positive letter add one in its column and advance by
the letter. For a negative letter first move by the inverse permutation
and subtract one in the corresponding positive column at the new vertex.
Each path closes. This is~\eqref{eq:deck-law} on $\Omega$.
Take rows $0,\ldots,16,18$ and columns, in order,
\[
 0,1,2,3,4,5,7,8,9,11,13,20,21,22,23,25,26,29.
\]
The determinant is $-1$. For the necessary lower bound on rank one can
instead check these rows modulo two, in hexadecimal with the first column
the low bit:
\begin{center}
\ttfamily
11004 07099 011d6 0a1b8 1429c 080a8 38502 01540 12084\\
001c0 01201 00239 00002 00c0f 0433c 003c4 00208 00200
\end{center}
Eliminating the lowest set bit of each incoming row by exclusive-or with
the stored row at that bit until a new pivot is found gives eighteen
pivots. Thus $b_1(H)\le 40-18-19=3$.

Every abelian subgroup $D\le S_6$ has at least four orbits on $\Omega$.
Indeed, on each orbit in $I$ its induced action is regular since the
stabilizer of one point fixes that entire orbit. Restriction embeds $D$
into the product of the induced groups, so its order is at most the
product of the orbit sizes. A product at most six suffices. For $4+2$
the intersection size with the four-set splits $\Omega$ into invariant
sets of sizes $4,12,4$, and $|D|\le8$ forces at least two orbits in the
middle. For $3+3$ the first intersection size takes four values. For
$2+2+2$ the intersection vectors include all six permutations of $(0,1,2)$
and also $(1,1,1)$. These exhaust the remaining partitions.

If $G=\pi_1 M$ as in the statement, the connected cover $N$ corresponding
to $H$ therefore has at least four tori over any one boundary torus.
Indeed the components correspond by path lifting to the orbits of its
abelian fundamental group on the fiber $\Omega$. This requires no boundary
injectivity. If the boundary components of $N$ have genera $g_1,\ldots,g_k$,
the rational pair sequence as above gives $b_2(N)\ge k-1$, and doubling
gives $\chi(N)=\chi(\partial N)/2=k-\sum_j g_j$. Since $b_3(N)=0$,
\[
  b_1(H)=b_1(N)=1+b_2(N)-\chi(N)\ge\sum_j g_j\ge4,
\]
a contradiction. Finally $c,aca^{-1}\in\ker\sigma_W$ since $B^3=1$,
so $w=s^n$ qualifies. In Proposition~\ref{prop:six-perturb} the extra
relators are killed by $T$ and hence by $\sigma_W$.
\end{proof}

\begin{remark}[Scope]\label{rem:six-scope}
Theorem~\ref{thm:triples} needs neither $w\in W''$ nor a character
surviving the extra relations. We retain all hypotheses of
Proposition~\ref{prop:six-perturb} for the orbit claims. We do not
decide whether different $n$ give nonisomorphic groups or whether
the killers $ab^j$ with $3\nmid j$ have pairwise disjoint signed orbits.
\end{remark}

\section{Verification and reproducibility}\label{sec:checks}

\subsection*{Finite calculations}
The following gives a reproducible algorithm for Table~\ref{tab:six-census}.
Represent a permutation by its six images in order. Compose by array
lookup. To generate a subgroup, start with the identity and add right
products by the generators until stable. In the following loops discard
odd permutations by inversion parity. Use the words
in~\eqref{eq:six-relators} with these operations.
\begin{verbatim}
for D in permutations(0,...,5):
    if odd(D) or size(group(A,D)) != 720: continue
    if D != min(A^k D A^(-k) for k = 0,...,5): continue
    for j = 0,...,19:
        P = A D^(-3j)
        R = r(P,D)
        S = s(P,D)
        for n = 0,...,59:
            if R == identity: record(D,j,n)
            R = R S
\end{verbatim}
For each required shift matrix use the corresponding permutations,
initialize $x,y$ to the twelve successive unit-coordinate tests and
evaluate by~\eqref{eq:deck-law}, storing each output as a column.
For the two exceptional $D$ check that $M_{s^5}$ is nonzero and all
its two-row, two-column determinants vanish. Evaluate the stated
six-column determinants by rational elimination with row swaps.
Independent finite calculations reproduced the table and the triple
minor. The permutation census alone concerns residues. The rank-one
argument extends the shift calculation to every integer exponent.

\subsection*{Formal evidence and access}
Private Lean 4.34.1 sources include normalization and normal-generation
lemmas, an ordinary-orbit result for parametrized torus knots, and
conditional holonomy and amalgam arguments. Other modules give an
abstract finite-cover avoidance implication, integral permutation lifts,
a coarse response bound and a qualitative family of groups with perfect
derived subgroup. The general classical reduction in those sources
allows a residual case. They do not supply a formal proof of
Theorem~\ref{thm:classical-main}, the geometric inputs of
Proposition~\ref{prop:knot-covers}, the sharp numerical bounds in
Section~\ref{sec:six-sheets} or the two cover obstructions.
These proofs use none of those modules as axioms. Earlier logs concern
their own source versions. The present review inspected declarations
without rebuilding the Lean developments. The source modules, logs and
test programs are private, with no public deposit asserted. All finite
inputs, algorithms and certificates needed for the paper are given here.
\bibliographystyle{amsplain}
\bibliography{references}

\end{document}